\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rank-one perturbations and the spectral detection of invariant subspaces},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Spectral realization and detection by perturbations on a subspace},
  pdfkeywords={Rank-one perturbations, invariant subspaces, transitive operators, spectral radii, quasinilpotent operators}}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N_0}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\F}{\mathcal F}
\newcommand{\RR}{\mathcal R}
\newcommand{\LL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\spn}{\overline{\operatorname{span}}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\sigs}{\sigma_{\mathrm{simp}}}
\newcommand{\sigd}{\sigma_{\mathrm d}}
\newcommand{\Nev}{\mathcal T}
\newcommand{\av}{\operatorname{av}}
\newcommand{\nbar}{\overline N}
\newcommand{\Nsimple}{N_{\mathrm{simp}}}
\title[Rank-one perturbations and invariant subspaces]{Rank-one perturbations and the spectral detection of invariant subspaces}
\author{Daniel Kmita}
\address{Daniel Kmita, Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Campus Universit\'ario, Trindade, 88040-900 Florian\'opolis, SC, Brazil}
\email{danieljkm77@gmail.com}
\author{Carlos Lizama}
\address{Carlos Lizama (corresponding author), Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Av. Libertador Bernardo O'Higgins 3363, Estaci\'on Central, 9170022 Santiago, Chile}
\email{carlos.lizama@usach.cl}
\date{}
\begin{document}

\begin{abstract}
We answer both questions of Tcaciuc on rank-one perturbations of quasinilpotent operators in the negative. On a separable infinite-dimensional complex Hilbert space, we construct for each rank-one \(F\) a quasinilpotent \(T\) without nontrivial closed invariant subspaces such that \(T+F\) remains quasinilpotent. More generally, we prescribe the nonzero spectrum of \(T+F\) with algebraic multiplicities and finitely many scalar moments.

Rank-one perturbations supported on a nonzero closed subspace \(E\) detect the existence of nontrivial closed invariant subspaces exactly when \(E\) has finite codimension. In codimension \(d<\infty\), a countable family of rank-one perturbations determines a transitive operator up to similarity from spectral radii alone. For our tests of norm \(m\) on two rays, errors \(o(m^{-2d})\) suffice and \(O(m^{-2d})\) can fail. In infinite codimension, a transitive quasinilpotent and a compact quasinilpotent can have identical spectra after every bounded perturbation supported on \(E\).

Finally, we construct one transitive quasinilpotent operator for which every rank-one perturbation has infinitely many distinct nonzero eigenvalues and a hyperinvariant half-space.
\end{abstract}
\maketitle

\section{Introduction}

Can the spectra of rank-one perturbations distinguish a transitive operator from a compact one? We give a sharp criterion in terms of where the perturbations act. We also answer both questions of Tcaciuc \cite[\S4]{Tc} in the negative.

Throughout the paper \(H\) is a separable infinite-dimensional complex Hilbert space. We call \(T\in\B(H)\) \emph{transitive} if every nonzero vector is cyclic for \(T\). Equivalently, \(T\) has no nontrivial closed invariant subspace.

A quasinilpotent operator has spectrum \(\{0\}\). Tcaciuc's questions concern the identity
\[
          \sigma(T)=\sigma(T+F)=\{0\},\qquad \operatorname{rank} F=1.
\]
\noindent\textbf{Question 1.} Does every quasinilpotent \(T\) admit such an \(F\)?
Theorem~\ref{thm:all} gives one \(T\) for which \emph{every} rank-one perturbation creates infinitely many nonzero eigenvalues.

\smallskip
\noindent\textbf{Question 2.} Does the identity force \(T\) to have a nontrivial closed invariant subspace?
Theorem~\ref{thm:main} gives a transitive counterexample for \emph{every prescribed} \(F\). This proves sharpness of Tcaciuc's theorem \cite[Theorem~2.3]{Tc}. Two distinct nonzero parameters \(\alpha\) for which \(T+\alpha F\) is quasinilpotent force an invariant subspace for a quasinilpotent \(T\). One does not suffice.

\subsection{Prescribing a spectrum while retaining transitivity}
Fix \(F=x\otimes\varphi\), where \(Fy=\varphi(y)x\). The freedom in Question~2 extends to an inverse spectral problem. We write \(\sigd(B)\) for the discrete spectrum counted with algebraic multiplicities and \(\sigs(B)\) for the set of algebraically simple isolated eigenvalues.

\begin{mainthm}[Spectral realization under transitivity]\label{thm:main}
Let \(F=x\otimes\varphi\) have rank one. Let \(\Lambda\) be a multiset of nonzero complex numbers with only finitely many entries of modulus at least \(\varepsilon\) for each \(\varepsilon>0\). Given an integer \(N\ge0\) and \(c_1,\ldots,c_N\in\C\), there is a transitive quasinilpotent \(T\in\B(H)\) such that
\begin{equation}\label{eq:conclusion}
 \sigd(T+F)=\Lambda,\qquad \varphi(T^jx)=c_j\quad(1\le j\le N).
\end{equation}
The spectrum of \(T+F\) consists of zero and the entries of \(\Lambda\). Each nonzero eigenvalue has geometric multiplicity one. We can choose \(T\) so that for every \(\alpha\ne0,1\) and every \(p>0\),
\[
     \sum_{\mu\in\sigs(T+\alpha F)\setminus\{0\}}|\mu|^p=\infty .
\]
\end{mainthm}

The empty multiset gives the answer to Question~2. Even then we can prescribe the moments in \eqref{eq:conclusion}. The zeroth moment \(\varphi(x)=\operatorname{tr} F\) is fixed. For example, if \(F^2=0\), we can require \(FT^jF=0\) for \(0\le j<k\) and \(FT^kF=F\) for any prescribed \(k\ge1\), since \(FT^jF=\varphi(T^jx)F\).

Hansmann's method \cite{Hansmann} already permits the spectral and moment prescriptions in \eqref{eq:conclusion}, as we explain in Section~\ref{sec:zeros}. The difficulty is to make \emph{every} nonzero vector cyclic while keeping these data fixed. Compact models, including the exceptional example of Tcaciuc \cite[\S2]{Tc}, necessarily have invariant subspaces by Aronszajn and Smith \cite{AS}.

For a transitive quasinilpotent \(T\), at most one nonzero \(\alpha\) can give \(T+\alpha F\) finite spectrum \cite[Proposition~2.4]{Tc}, \cite[Proposition~6.6 and Corollary~6.7]{BDKMP}. We realize every finite list at that parameter, normalized to \(1\). We can also prescribe a triple eigenvalue at \(2\) and simple eigenvalues \(1/\log(j+2)\), \(j\ge1\). The finiteness condition in Theorem~\ref{thm:main} is necessary since the essential spectrum remains \(\{0\}\).

\subsection{Which perturbations detect transitivity?}
For a nonzero closed subspace \(E\subseteq H\) write \(P=P_E\) for the orthogonal projection onto \(E\) and set
\[
       \mathcal R_E=\{R\in\B(H):R=PRP\}.
\]
Such perturbations map \(E\) into \(E\) and vanish on \(E^\perp\). The data are indexed by \(R\), so we compare two operators after adding the \emph{same} perturbation to each. Write \(r(\cdot)\) for the spectral radius.

\begin{mainthm}[Detection by perturbations and codimension]\label{thm:detect}
Let \(E\ne\{0\}\) be closed in \(H\).
\begin{enumerate}
\item[\textup{(i)}] If \(\dim E^\perp<\infty\), there is a countable family \(\mathcal D_E\) of rank-one operators in \(\mathcal R_E\) with the following property. If \(T\in\B(H)\) is transitive and \(S\in\B(H)\) satisfies
\[
            r(T+R)=r(S+R)\qquad(R\in\mathcal D_E),
\]
then \(TV=VS\) for a bounded isomorphism \(V=I_E\oplus V_0\) of \(H\). In particular, \(S\) is transitive.
\item[\textup{(ii)}] If \(\dim E^\perp=\infty\), there are a transitive quasinilpotent \(T\) and a compact quasinilpotent \(K\) such that
\begin{equation}\label{eq:allR}
            \sigma(T+R)=\sigma(K+R)\qquad(R\in\mathcal R_E).
\end{equation}
All the \(K+R\) vanish on a common reducing subspace of infinite dimension and codimension. On every relatively clopen part of the common spectrum avoiding zero, the corresponding Riesz restrictions of \(T+R\) and \(K+R\) are similar.
\end{enumerate}
In \textup{(ii)}, for any prescribed rank-one \(F\in\mathcal R_E\) and any data in Theorem~\ref{thm:main}, one can choose the same \(T\) to meet all those prescriptions.
\end{mainthm}

Thus the spectra of the rank-one perturbations supported on \(E\) determine whether an arbitrary bounded operator has a nontrivial closed invariant subspace exactly when \(E\) has finite codimension. Part~(i) needs no quasinilpotence. In part~(ii), even the full algebra \(\mathcal R_E\), isomorphic to \(\B(E)\), fails to distinguish the two operators. In particular, when \(E\) is infinite-dimensional the equality includes perturbations of infinite rank.

For a fixed quasinilpotent \(T\) and a fixed \(E\) of infinite codimension, we also characterize when a compact model exists. The criterion is compactness of every compression \(PT^n|_E\), \(n\ge1\) (Theorem~\ref{thm:model}). The accuracy required in part~(i) is sharp. For \(d=\dim E^\perp<\infty\), we use perturbations \(m e^{i\beta}P_x\), where \(m\) is a positive integer, \(\beta\) takes two fixed values and \(P_x\) is the orthogonal projection onto \(\C x\). Errors \(o(m^{-2d})\) in the radii still suffice for similarity. With errors \(O(m^{-2d})\), the comparison operator \(S\) can have any prescribed nonzero discrete spectrum allowed in Theorem~\ref{thm:main} (Proposition~\ref{prop:sharp}).

\subsection{One operator and all rank-one perturbations}
A \emph{half-space} is a closed subspace of infinite dimension and infinite codimension. It is hyperinvariant for an operator if every operator in its commutant leaves the subspace invariant. The order of the quantifiers matters. In Theorem~\ref{thm:main} we choose \(T\) after fixing \(F\). To answer Question~1 we must choose one operator before any perturbation is given.

\begin{mainthm}[Hyperinvariant half-spaces in every rank-one direction]\label{thm:all}
There exists a transitive quasinilpotent \(A\in\B(H)\) such that, for every rank-one \(R\in\B(H)\), the operator \(A+R\) has infinitely many distinct nonzero eigenvalues and a hyperinvariant half-space. The rank restriction is sharp. For the same \(A\) there exists a rank-two \(D\) with \(D^2=0\) such that \(A+\alpha D\) is similar to \(A\) for every \(\alpha\in\C\).
\end{mainthm}

Building on \cite{APTT}, Popov and Tcaciuc \cite{PT} proved that every bounded operator on a separable infinite-dimensional reflexive complex Banach space admits a perturbation of rank at most one with an invariant half-space. Tcaciuc \cite{TcDuke} extended the result to all infinite-dimensional complex Banach spaces. One may take the perturbation arbitrarily small \cite{Muller,TcJFA}. For quasinilpotent operators on \(H\) with no eigenvalues for the operator or its adjoint, one may prescribe the range or kernel \cite[Theorems~2.11 and~2.12]{TW}. Under these hypotheses, Tcaciuc \cite[Theorem~3.3]{Tc} obtained an invariant half-space along each rank-one direction with at most two nonzero exceptional scalars.

Theorem~\ref{thm:all} gives a single transitive Hilbert space operator with no exceptions in any rank-one direction. Bra\v{c}i\v{c} and Kandi\'c \cite[Corollary~6.5]{BK} obtained infinitely many spectral components along one direction for a compact operator. A draft deposited by Noel \cite{Noel} proposes a negative answer to Question~1 on \(\ell^1\) and gives the hyperinvariant half-space argument. Our proof on \(H\) uses a subsequence of powers from Badea \cite[Theorem~A(d)]{BadeaPower}. Section~\ref{sec:decay} explains the relation to \cite{BDKMP,Noel} and treats the monotone shift problem following \cite[Theorem~6.3]{BDKMP}.

\subsection{Quantitative consequences and a compact model}
A \emph{gauge} is a nondecreasing function \(h:(0,\infty)\to(0,\infty)\) with \(h(t)\to0\) as \(t\downarrow0\). Set \(h(0)=0\). The construction in Theorem~\ref{thm:main} gives the following strengthening.

\begin{corollary}[Simultaneous divergence]\label{cor:gauges}
For any sequence of gauges \((h_k)_{k\ge1}\), the operator \(T\) in Theorem~\ref{thm:main} can also be chosen so that
\begin{equation}\label{eq:divergence}
  \sum_{\mu\in\sigs(T+\alpha F)\setminus\{0\}} h_k(|\mu|)=\infty
       \qquad(\alpha\in\C\setminus\{0,1\},\ k\ge1).
\end{equation}
This includes the case \(\sigma(T)=\sigma(T+F)=\{0\}\).
\end{corollary}

For instance, we can require divergence for \(h(t)=\exp(-1/t)\). The gauges must be specified in advance. Once \(T\) as in Corollary~\ref{cor:gauges} and \(\alpha\ne0,1\) are fixed, list the simple nonzero eigenvalues \(\mu_n\) in nonincreasing order of modulus. Then \(h(t)=(1+\#\{j:|\mu_j|\ge t\})^{-2}\) is a gauge with \(h(|\mu_n|)\le(1+n)^{-2}\).

If we compare spectra only on the line \(\C F\), we can choose a compact model whose entire invariant subspace lattice is a chain. This compact operator differs from the one with a common zero summand in Theorem~\ref{thm:detect}.

\begin{corollary}[Identical spectra in a fixed rank-one direction]\label{cor:pair}
Let \(T\) and \(F=x\otimes\varphi\) be as in Theorem~\ref{thm:main}. There is a compact quasinilpotent \(K\) on \(H\) such that
\[
 \varphi(K^jx)=\varphi(T^jx)\quad(j\ge0),\qquad
 \sigd(K+\alpha F)=\sigd(T+\alpha F)\quad(\alpha\in\C).
\]
The nonzero closed invariant subspaces of \(K\) form a strictly decreasing chain with exactly one member of each finite codimension.
\end{corollary}

In particular, \(\sigma(K+\alpha F)=\sigma(T+\alpha F)\) for every \(\alpha\in\C\), with matching algebraic multiplicities away from zero. We prove Corollary~\ref{cor:pair} in Section~\ref{sec:compactmodel}.

How fast can the singular values \(s_n(K)\), listed in nonincreasing order from \(n=1\), tend to zero? Even agreement at a single \(\alpha\ne0,1\) imposes a restriction.

\begin{corollary}[Singular values of compact realizations]\label{cor:rates}
Given the data of Theorem~\ref{thm:main}, the gauges in Corollary~\ref{cor:gauges} and a positive sequence \(r_n\downarrow0\), one can choose \(T\) satisfying both conclusions so that every compact \(K\) with \(\sigma(K+\alpha F)=\sigma(T+\alpha F)\) for some \(\alpha\ne0,1\) satisfies
\begin{equation}\label{eq:rates}
   \sum_{n\ge1}h_k(s_n(K))=\infty\quad(k\ge1),\qquad
   \limsup_{n\to\infty}\frac{s_n(K)}{r_n}=\infty .
\end{equation}
\end{corollary}

Here equality of spectra as sets suffices. In particular, we can exclude any prescribed upper bound of the form \(s_n(K)=O(r_n)\) for all compact realizations in Corollary~\ref{cor:pair}. Even without prescribing \(r_n\), divergence of all positive power sums in Theorem~\ref{thm:main} rules out every Schatten class \(\mathcal S_p\), \(0<p<\infty\), as we show in Section~\ref{sec:rates}.

\subsection{Strategy of proof}
The arguments for the three theorems have different starting points. Theorem~\ref{thm:detect} recovers the compressed powers of an operator from large perturbations along two rays. In finite codimension a finite list of powers suffices. In infinite codimension we realize an entire sequence of compact compressions on separate finite chains. Theorem~\ref{thm:all} uses a decay estimate along one subsequence of powers to rule out every rank-one perturbation with finite spectrum.

The main construction is for Theorem~\ref{thm:main}.
The scalar determinant introduced in Section~\ref{sec:determinant} determines the spectral data along \(F\). To make every nonzero vector cyclic, we must also control its orbit. The case of an empty list explains why we use infinite-dimensional models at every stage. If \(a\) is a nilpotent matrix with a cyclic vector \(e\), its scalar determinant \(G_{a,e,\psi}\) is a polynomial. If this polynomial is zero-free and equals one at the origin, it is identically one, and cyclicity forces \(\psi=0\). We therefore work with infinite weighted shifts and pass between stages through finite compressions.

The spectral constraint is encoded as \(G_n=\Omega\exp g^{(n)}\), where \(\Omega\) carries the prescribed zeros and \(g^{(n)}\) is a polynomial. The boundary weights are allowed to tend to zero arbitrarily slowly, so that the model accommodates an entire function \(\Omega\) of any order. Lemma~\ref{lem:tail} identifies the cyclic subspaces of these shifts. At each extension we replace \(G\) by
\[
                 \widetilde G(z)=G(z)\exp\Xi(z^{-1},\eps z^d).
\]
The polynomial \(\Xi\) records the change of cyclic vector. Its degrees are fixed before the new block length \(d\), which makes the additional exponent vanish to any prescribed order at zero. Lemma~\ref{lem:interpolation} realizes the resulting coefficients by a bounded functional close to the preceding one.

Transitivity comes from two coupled copies of a finite compression \(a\). The new operator \(S\) is close to a direct sum of copies of \(a\), extended by zero, while \(S^d/\eps\) is close to \(-a\) on one distinguished copy, to \(a\) on the other, and to zero elsewhere. The multipliers of \cite[Lemmas~3.1 and~3.2]{Claude} then allow polynomials in \(S\) to act independently on these copies. A diagonal embedding and an averaging argument transfer this local orbit control to every nonzero vector in the limit.

This part of the construction uses the Hilbert space coupled blocks of \cite{Claude} and their quasinilpotent versions in \cite{BadeaBlocks,BadeaPower}. Tao \cite[\S\S8, 9 and~11]{Tao} explains the orbit estimates and the passage to the limit. The earlier Banach space constructions of Enflo \cite{Enflo} and Read \cite{Read} provide the historical setting. Read's operator on \(\ell^1\) is quasinilpotent.

Finally, at step \(j\) we choose \(d\) so that one high Taylor coefficient of the exponent forces rapid growth of the determinant on an interval of radii. Later steps leave this coefficient unchanged. We choose the growth target using the first \(j\) gauges. Nevanlinna's second main theorem then gives enough simple solutions of the scalar spectral equation to force \eqref{eq:divergence}. The same intervals work for all \(\alpha\ne0,1\), even though the exceptional radii in Nevanlinna's theorem can depend on the parameter.

In \cite[Theorem~B]{KL}, we obtained growth beyond every finite order along the positive ray, in the sense of a limsup, for every nonzero pair defining a scalar resolvent coefficient. Here we control one coefficient while preserving its prescribed zeros and moments.

Section~\ref{sec:determinant} establishes the scalar spectral identities and the multiplicity formula. Section~\ref{sec:detect} proves Theorem~\ref{thm:detect} assuming Theorem~\ref{thm:main}. We state the extension proposition in Section~\ref{sec:models} and prove it in Sections~\ref{sec:matrices} and~\ref{sec:interpolation}. Sections~\ref{sec:limit} and~\ref{sec:spectra} complete the limit construction and the spectral conclusions. The proof of Theorem~\ref{thm:all}, independent of the other two, is given in Section~\ref{sec:decay}.

\section{The scalar determinant}\label{sec:determinant}

\subsection{The spectral equation}
For a quasinilpotent \(T\) on a complex Banach space \(X\) and a rank-one \(F=x\otimes\varphi\), define the entire function
\begin{equation}\label{eq:G}
 G_{T,x,\varphi}(z)=1-z\varphi((I-zT)^{-1}x)
                 =1-\sum_{j\ge0}\varphi(T^jx)z^{j+1}.
\end{equation}
The factorization
\begin{equation}\label{eq:factor}
 I-z(T+\alpha F)=(I-zT)
       \big[I-\alpha z\big((I-zT)^{-1}x\big)\otimes\varphi\big]
\end{equation}
gives, for \(z\alpha\ne0\),
\begin{equation}\label{eq:eigen}
 z^{-1}\in\sigma(T+\alpha F)
 \quad\Longleftrightarrow\quad G_{T,x,\varphi}(z)=1-\alpha^{-1}.
\end{equation}
Section~\ref{sec:multiplicity} shows that, on \(H\), the order of a zero of \(G_{T,x,\varphi}-(1-\alpha^{-1})\) equals the algebraic multiplicity of the corresponding eigenvalue. By \eqref{eq:G}, \(G_{T,x,\varphi}\equiv1\) if and only if the cyclic subspace of \(x\) lies in \(\ker\varphi\). In that case every multiple of \(F\) preserves quasinilpotence.

\subsection{Algebraic multiplicities}\label{sec:multiplicity}
For the multiplicity statement, assume that the underlying space is \(H\) and write \(G=G_{T,x,\varphi}\). We give the argument behind \eqref{eq:eigen}, also used in \cite[Propositions~5.3 and~6.6]{BDKMP}. Write \(R(\lambda)=(\lambda I-T)^{-1}\) for \(\lambda\ne0\) and define
\[
 D_\alpha(\lambda)=1-\alpha\varphi(R(\lambda)x)
                  =1-\alpha+\alpha G(1/\lambda).
\]
Since \(D_\alpha(\lambda)\to1\) as \(|\lambda|\to\infty\), its zeros are isolated in \(\C\setminus\{0\}\). At a zero \(\lambda_0\), the eigenvalue equation is \(y=\alpha\varphi(y)R(\lambda_0)x\). Hence the eigenspace is spanned by \(R(\lambda_0)x\). Away from the zeros the rank-one resolvent formula gives
\[
 (\lambda I-T-\alpha F)^{-1}-R(\lambda)
     =\frac{\alpha R(\lambda)x\otimes(\varphi R(\lambda))}
                 {D_\alpha(\lambda)}.
\]
Since \(R'(\lambda)=-R(\lambda)^2\), the trace of the right side is
\[
  \frac{\alpha\varphi(R(\lambda)^2x)}{D_\alpha(\lambda)}
          =\frac{D_\alpha'(\lambda)}{D_\alpha(\lambda)}.
\]
Integrate the resolvent identity around a positively oriented circle about \(\lambda_0\) that excludes the origin and all other zeros of \(D_\alpha\), and divide by \(2\pi i\). The term \(R(\lambda)\) integrates to zero. The difference is continuous in trace norm on this circle, so the Riesz projection is trace class. Being a projection, it has finite rank equal to its trace. The argument principle now identifies this rank with the order of the zero of \(D_\alpha\) at \(\lambda_0\). Inversion preserves that order.

The essential spectrum of a quasinilpotent operator on \(H\) is \(\{0\}\). Indeed, its image in the Calkin algebra is quasinilpotent, and the spectrum in this unital Banach algebra is nonempty. Compact perturbations preserve the essential spectrum. In particular, zero belongs to \(\sigma(T+\alpha F)\) for every \(\alpha\), and every nonzero spectral point is accounted for by the scalar equation and the preceding multiplicity calculation.

\subsection{Prescribing zeros and finitely many moments}\label{sec:zeros}
The freedom to choose the unperturbed operator matters. For a fixed self-adjoint operator with simple, uniformly separated discrete spectrum, Dobosevych and Hryniv \cite[Theorems~3.1 and~4.1]{DH} characterize the admissible spectra by summability of the eigenvalue displacements after enumeration. When the unperturbed operator may vary, Hansmann \cite[Theorem~1.3 and Corollary~1.5]{Hansmann} obtained a general spectral realization theorem.

Hansmann's method already allows the finite moment conditions in our setting. To see this, choose an entire function \(\Omega\) with \(\Omega(0)=1\) and zeros precisely at \(1/\lambda\), \(\lambda\in\Lambda\), with the prescribed orders. Such a function exists by the Weierstrass factorization theorem. For a finite list take
\[
                    \Omega(z)=\prod_{\lambda\in\Lambda}(1-\lambda z),
\]
with the empty product equal to one. Put \(c_0=\varphi(x)\). Taking a Taylor polynomial of a local logarithm gives a polynomial \(q\) such that
\[
 D(z)=\Omega(z)e^{q(z)}
       =1-\sum_{j=0}^N c_jz^{j+1}-z^{N+2}+O(z^{N+3}).
\]
The extra term ensures that \(D\) is nonconstant. Hansmann's Theorem~2.3(ii) on \(\C\setminus\{0\}\) realizes \(1-D(1/\lambda)\) as a scalar resolvent coefficient of a bounded quasinilpotent operator. The coefficient of \(1/\lambda\) is \(c_0\), so his Lemma~3.4 transfers the rank-one operator to \(F\) by similarity.

\section{Spectral detection on a subspace}\label{sec:detect}

The proof of Theorem~\ref{thm:detect}\textup{(i)} is independent of Theorem~\ref{thm:main}. We use the moment prescription in Theorem~\ref{thm:main} for the sharpness example and its transitive realization for part~(ii). Let \(E\ne\{0\}\) be closed and put
\[
 C_j(A)=PA^j|_E,\qquad
 G_A(z)=P(zI-A)^{-1}|_E\quad (z\notin\sigma(A)).
\]
Here and below \(P=P_E\). We use \(G_A\) for the compressed resolvent and \(G_{A,x,\varphi}\) for the scalar determinant in \eqref{eq:G}. Near infinity,
\[
        G_A(z)=\sum_{j\ge0}z^{-j-1} C_j(A).
\]
The moments \(C_j(A)\) carry the information common to the two parts of the theorem.

\subsection{Recovering compressed moments}
Inner products are linear in the first variable, and \(y^*(v)=\ip{v}{y}\). For \(x,y\in E\) and \(|z|>\norm A\), the resolvent factorization gives
\begin{equation}\label{eq:compressedrank}
 z\in\sigma(A+\alpha x\otimes y^*)
 \quad\Longleftrightarrow\quad
 \alpha\ip{G_A(z)x}{y}=1 .
\end{equation}
For fixed nonzero \(x,y\) the set of such \(\alpha\) is empty if the coefficient vanishes and otherwise consists of its reciprocal. Thus agreement of the spectra for all rank-one perturbations in \(\mathcal R_E\) determines all \(C_j(A)\). A countable family of spectral radii suffices.

For a unit vector \(x\in E\), set \(P_x=x\otimes x^*\). Choose a countable dense subset \(\mathcal U\) of the unit sphere of \(E\) and a real \(\theta\) with \(\theta/\pi\) irrational. Put
\begin{equation}\label{eq:tests}
 \mathcal D_E=\{m e^{i\beta} P_x:x\in\mathcal U,\ m=1,2,\ldots,\
                                  \beta\in\{0,\theta\}\}.
\end{equation}

\begin{lemma}[Two rays of spectral radii]\label{lem:tworays}
Let \(A,B\in\B(H)\) and \(l\ge1\) be an integer. Suppose that for every \(x\in\mathcal U\) and \(\beta\in\{0,\theta\}\),
\begin{equation}\label{eq:little}
 r(A+m e^{i\beta}P_x)-r(B+m e^{i\beta}P_x)
                =o(m^{1-l})\qquad(m\to\infty).
\end{equation}
Then \(C_j(A)=C_j(B)\) for \(0\le j\le l\). In particular, exact equality on \(\mathcal D_E\) determines every compressed moment.
\end{lemma}
\begin{proof}
Fix \(x\) and let
\[
 f_A(w)=w\ip{(I-wA)^{-1}x}{x}
       =w+\sum_{j\ge1}\ip{C_j(A)x}{x}w^{j+1}.
\]
Its local inverse \(g_A\) at zero satisfies \(g_A(w)=w h_A(w)\), with \(h_A\) holomorphic and \(h_A(0)=1\). Choose a disc about zero on which \(f_A\) is injective, of radius less than \(1/(1+\norm A)\). By \eqref{eq:compressedrank}, for sufficiently large \(m\) the only spectral point of \(A+m e^{i\beta}P_x\) outside the disc of reciprocal radius is \(1/g_A(e^{-i\beta}/m)\). This point tends to infinity in modulus. Consequently
\[
         r(A+m e^{i\beta}P_x)=\frac{m}{|h_A(e^{-i\beta}/m)|}.
\]
The same formula holds for \(B\), with its own inverse germ.

Take the branch \(q=\log(h_A/h_B)\) with \(q(0)=0\). Both radii are asymptotic to \(m\), so \eqref{eq:little} implies
\[
        \re q(e^{-i\beta}/m)=o(m^{-l})\qquad(\beta=0,\theta).
\]
If the first nonzero coefficient of \(q\) had index \(k\le l\) and value \(a\), multiplication by \(m^k\) would give \(\re a=\re(ae^{-ik\theta})=0\). Since \(\sin(k\theta)\ne0\), this is impossible. This finite-order argument uses the same two-line principle as the holomorphic phase retrieval theorem of Perez \cite[Theorem~2.1]{Perez}.

It follows that \(g_A(w)-g_B(w)=O(w^{l+2})\). Composing with \(f_B\) and then applying \(f_A\) gives \(f_A(w)-f_B(w)=O(w^{l+2})\). Comparing coefficients, extending from \(\mathcal U\) by continuity and homogeneity, and using complex polarization prove the assertion.
\end{proof}

For rank-one projections the leading asymptotic \(r(A+\alpha P_x)\sim|\alpha|\) is a special case of \cite[Theorem~5.5]{BDKMP}. The lower-order terms carry the information about \(A\) in Lemma~\ref{lem:tworays}. For positive real multiples of \(P_x\) alone the radii always agree for \(A\) and \(A^*\), since taking adjoints preserves the spectral radius. The second ray resolves this ambiguity.

\subsection{Finite codimension}
The next argument is related to uniqueness of minimal realizations. For \(J:E\to H\) the inclusion, the transfer function of the system \((A,J,J^*,0)\) is \(wJ^*(I-wA)^{-1}J\). See Ball, Groenewald and ter Horst \cite[Theorem~1.5]{BGH} for state-space similarity and Augat, Martin and Shamovich \cite[Theorem~3.6]{AMS} for pseudo-similarity. Here the unknown operator \(S\) requires no minimality hypothesis. The finite moment count is consistent with the Ho--Kalman realization method \cite{HK}. Indeed, writing \(T=(T_{ij})_{i,j=1}^2\) relative to \(E\oplus E^\perp\), the Schur complement gives, for \(w\) near zero,
\[
  \left(\sum_{j\ge0}w^j C_j(T)\right)^{-1}
     =I_E-wT_{11}-w^2T_{12}(I-wT_{22})^{-1}T_{21}.
\]
The state space of \(T_{22}\) has dimension \(\dim E^\perp\). We give a direct argument.

\begin{proof}[Proof of Theorem~\ref{thm:detect}\textup{(i)}]
Put \(d=\dim E^\perp\). Lemma~\ref{lem:tworays} with \(l=2d+1\) gives
\begin{equation}\label{eq:momentfinite}
         C_j(T)=C_j(S)\qquad(0\le j\le2d+1).
\end{equation}
In fact the errors in \eqref{eq:little} need only be \(o(m^{-2d})\). For \(A\in\B(H)\) put
\[
          \mathcal L_j(A)=E+AE+\cdots+A^jE .
\]
Each sum is closed because it contains the closed finite-codimensional subspace \(E\). If two consecutive sums coincide then the first is invariant under \(A\). Hence \(\mathcal L_d(T)=H\), since each strict increase reduces codimension by at least one. As \(T^*\) is transitive by orthogonal complementation, \(\mathcal L_d(T^*)=H\) as well.

Define \(V\) on \(\mathcal L_{d+1}(S)\) by
\[
        V\left(\sum_{j=0}^{d+1} S^jx_j\right)
           =\sum_{j=0}^{d+1} T^jx_j,\qquad x_j\in E.
\]
If the argument is zero, then by \eqref{eq:momentfinite} its proposed image \(u\) satisfies \(PT^ku=0\) for \(0\le k\le d\). Thus \(u\perp\mathcal L_d(T^*)\), so \(u=0\). This proves that \(V\) is well defined. It fixes \(E\), satisfies \(PV=P\) and maps \(\mathcal L_d(S)\) onto \(H\).

In particular \(V\) maps \(\mathcal L_d(S)\cap E^\perp\) onto \(E^\perp\). The latter has dimension \(d\), so the two spaces coincide and this restriction \(V_0\) is invertible. We obtain \(\mathcal L_d(S)=H\) and \(V=I_E\oplus V_0\) with bounded inverse. Representing any vector by powers up to \(d\) and using the definition up to \(d+1\) gives \(TV=VS\). Conversely, such a \(V\) commutes with every \(R\in\mathcal R_E\), so the perturbed operators are similar for all these \(R\).
\end{proof}

\subsection{Sharpness of the accuracy in finite codimension}
We use the moment prescription in Theorem~\ref{thm:main} to show that the last moment in \eqref{eq:momentfinite} is necessary.

\begin{proposition}[Optimality of the exponent]\label{prop:sharp}
Suppose \(\dim E^\perp=d<\infty\). Given any \(\Lambda\) as in Theorem~\ref{thm:main}, there exist a transitive quasinilpotent \(T\) and a rank-one perturbation \(S\) of \(T\) with \(\sigd(S)=\Lambda\) such that
\[
 C_j(S)=C_j(T)\quad(0\le j\le2d),\qquad
 C_{2d+1}(S)\ne C_{2d+1}(T).
\]
For each fixed unit vector \(x\in E\) and real \(\beta\), as \(m\to\infty\),
\begin{equation}\label{eq:big}
 r(T+m e^{i\beta}P_x)-r(S+m e^{i\beta}P_x)=O(m^{-2d}).
\end{equation}
In particular, taking \(\Lambda\ne\varnothing\) gives an \(S\) with a nontrivial closed invariant subspace.
\end{proposition}
\begin{proof}
First suppose \(d\ge1\). Choose \(v\ne0\) and a nonzero functional \(\psi\) with \(\psi(v)=1\) if \(d=1\) and \(\psi(v)=0\) otherwise. By Theorem~\ref{thm:main} there exists a transitive quasinilpotent \(T\) such that \(S=T+v\otimes\psi\) satisfies \(\sigd(S)=\Lambda\) and
\[
       \psi(T^jv)=0\quad(0\le j<d-1),\qquad
       \psi(T^{d-1}v)=1 .
\]
Let \(U=\operatorname{span}\{T^jv:0\le j<d\}\) and
\(E'=\bigcap_{j=0}^{d-1}\ker(\psi T^j)\). The matrix
\((\psi(T^{i+j}v))_{0\le i,j<d}\) has ones on the antidiagonal and zeros above it. It is invertible, so \(H=E'\oplus U\) with \(\dim U=d\). A bounded isomorphism takes these summands to \(E\) and \(E^\perp\), respectively. Conjugate \(T,S\) by this isomorphism, transporting \(v\) and \(\psi\) accordingly. In the resulting coordinates,
\[
      PT^j v=0,\quad \psi T^j|_E=0\qquad(0\le j<d).
\]

Every word in the expansion of \(S^n\) involving \(v\otimes\psi\) vanishes on compression unless it has at least \(d\) copies of \(T\) at each end. Thus the moments agree through \(2d\), and the first possible difference is
\[
   C_{2d+1}(S)-C_{2d+1}(T)=(PT^dv)\otimes(\psi T^d|_E).
\]
The first factor is nonzero, since otherwise \(U=E^\perp\) would be invariant. The second is nonzero because \(\mathcal L_d(T)=H\) and \(\psi\) annihilates \(\mathcal L_{d-1}(T)\). For \(d=0\) take any rank-one \(F\) and apply Theorem~\ref{thm:main} directly to \(S=T+F\). Then \(C_0(S)=C_0(T)=I_H\) and \(C_1(S)-C_1(T)=F\ne0\).

In the notation of Lemma~\ref{lem:tworays}, the moment equalities imply \(f_T-f_S=O(w^{2d+2})\). Local inversion gives the same estimate for \(g_T-g_S\), so \(h_T-h_S=O(w^{2d+1})\). The formula for the two radii proves \eqref{eq:big}. If \(\Lambda\ne\varnothing\), an eigenvector of \(S\) spans a proper invariant subspace.
\end{proof}

\subsection{Compact models in infinite codimension}
We first give a criterion that applies to an individual quasinilpotent operator. We use \(\sigma_{\mathrm{ess}}\) for the spectrum in the Calkin algebra.

\begin{theorem}[Compact realization of all supported perturbations]\label{thm:model}
Suppose \(\dim E^\perp=\infty\) and \(A\in\B(H)\) is quasinilpotent. The following conditions are equivalent.
\begin{enumerate}
\item Every \(C_n(A)\), \(n\ge1\), is compact.
\item There is a compact quasinilpotent \(K\) such that
\[
        \sigma(A+R)=\sigma(K+R)\qquad(R\in\mathcal R_E).
\]
\item There is a compact \(B\) such that \(r(A+R)=r(B+R)\) for every \(R\in\mathcal D_E\).
\end{enumerate}
Under these conditions, \(0\in\sigma_{\mathrm{ess}}(A+R)\) for all \(R\in\mathcal R_E\). One may choose \(K\) with the common reducing subspace and the Riesz similarities in Theorem~\ref{thm:detect}\textup{(ii)}.
\end{theorem}

The implication (2) to (3) is immediate. For (3) to (1), Lemma~\ref{lem:tworays} gives \(C_n(A)=C_n(B)\) for every \(n\), and \(B^n\) is compact for \(n\ge1\). The converse requires a single compact operator whose powers give all the prescribed compressions.

\begin{lemma}[Realization of compact moments]\label{lem:compactmom}
Let \(C_n\in\B(E)\) be compact for \(n\ge1\), with \(\norm{C_n}^{1/n}\to0\). If \(\dim E^\perp=\infty\), there is a compact quasinilpotent \(K\in\B(H)\) with \(PK^n|_E=C_n\) for every \(n\ge1\). We may arrange that \(K\) has an infinite-dimensional reducing zero summand in \(E^\perp\) of infinite codimension in \(H\).
\end{lemma}
\begin{proof}
Write \(C_n=U_n|C_n|\) for the polar decomposition and put
\[
       B_n=4|C_n|^{1/n}.
\]
Each \(B_n\) is compact and \(\norm{B_n}\to0\). We realize the \(n\)-th moment on a separate chain of length \(n\). For comparison, see the scalar shift construction in \cite[Theorem~4.3 and Corollary~4.4]{AMS} and the linearization of operator polynomials in \cite[Theorem~1]{KV}.

On the Hilbert direct sum
\[
       \mathcal H_0=E\oplus\bigoplus_{n\ge1}E^{\oplus n}
\]
write vectors as \((u,v)\), where \(v=(v_{n,j})_{1\le j\le n,\ n\ge1}\). Define \(W(u,v)=(0,w)\) by
\[
      w_{n,1}=2^{-n}B_nu,\qquad
      w_{n,j}=B_nv_{n,j-1}\quad(2\le j\le n).
\]
Truncation to the chains of length at most \(b\) gives a compact operator. The omitted first coordinates have operator norm at most
\((\sum_{n>b}4^{-n}\norm{B_n}^2)^{1/2}\), and the remaining omitted maps have norm at most \(\sup_{n>b}\norm{B_n}\). Thus \(W\) is compact. If \(W(u,v)=\lambda(u,v)\) with \(\lambda\ne0\), first \(u=0\) and then all coordinates vanish successively. Compactness now implies that \(W\) is quasinilpotent.

Define an isomorphism \(L\) by
\[
       L(u,v)=\left(u+\sum_{n\ge1}2^{-n}U_nv_{n,n},v\right).
\]
The sum is bounded by Cauchy--Schwarz, and subtraction gives the inverse. Identify \(H\) unitarily with \(\mathcal H_0\oplus Z\), keeping \(E\) as the first summand and leaving \(Z\subset E^\perp\) infinite-dimensional. This is possible since \(E^\perp\) is separable and infinite-dimensional. Let \(K=(LWL^{-1})\oplus0_Z\). Starting at \(u\in E\), the \(n\)-th power of \(W\) reaches exactly one terminal coordinate, the end of chain \(n\). Since \(L^{-1}\) fixes \(E\) pointwise, we get
\[
              PK^n|_E=2^{-2n}U_nB_n^n=C_n .
\]
The space \(\mathcal H_0\) is infinite-dimensional, so \(Z\) has infinite codimension.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:model}]
Assume (1). As \(\norm{C_n(A)}^{1/n}\le\norm{A^n}^{1/n}\to0\), Lemma~\ref{lem:compactmom} gives \(K\) with \(C_n(K)=C_n(A)\) for every \(n\ge0\). Every \(K+R\), \(R\in\mathcal R_E\), retains the reducing zero summand \(Z\). Fix such an \(R\) and write \(R_E=R|_E\).

\smallskip
\noindent\emph{Away from zero.}
The convergent resolvent series give \(G_A(z)=G_K(z)\) for every \(z\ne0\). In the decomposition \(E\oplus E^\perp\),
\[
  (zI-A)^{-1}(zI-A-R)
   =\begin{pmatrix} I_E-G_A(z)R_E&0\\ *& I_{E^\perp}\end{pmatrix}.
\]
Invertibility is equivalent to invertibility of the first diagonal block. The same formula for \(K\) proves equality of the spectra off zero.

\smallskip
\noindent\emph{At zero.}
For infinite-rank \(R\) we must still show that \(A+R\) cannot be invertible. In the Calkin algebra denote the images of \(A,R,P\) by \(a,b,p\) and put \(s=a+b\). Then \(a\) is quasinilpotent, \(b=pbp\) and \(pa^mp=0\) for \(m\ge1\). Thus \(ba^mp=0\) and induction gives \(s^nap=a^{n+1}p\). If \(s\) were invertible, then
\[
             ap=s^{-n}a^{n+1}p\longrightarrow0
\]
in norm. Hence \(ab=0\) and \((1-p)s^n=(1-p)a^n\) by induction. Multiplication on the right by \(s^{-n}\) now gives \(1-p=0\), contrary to \(\dim E^\perp=\infty\). This proves \(0\in\sigma_{\mathrm{ess}}(A+R)\) and establishes (2). In fact
\(\sigma_{\mathrm{ess}}(A+R)=\sigma_{\mathrm{ess}}(R)\). Away from zero the block factorizations for \(A\) and \(K\) differ by invertible factors, so Fredholmness agrees, and \(K\) is compact. At zero use the preceding argument and the infinite-dimensional kernel of \(R\).

\smallskip
\noindent\emph{Similarity on separated spectral sets.}
The preceding block factorization gives analytic equivalence of the two pencils off zero, after eliminating the lower left blocks. For the general similarity principle see Gohberg, Goldberg and Kaashoek \cite[Chapter~III, Theorem~2.2]{GGK}. Here we exhibit an intertwiner that also preserves the projection onto \(E\).

Set \(X=A+R\), \(Y=K+R\) and let \(\Delta\) be a nonempty relatively open and closed subset of their common spectrum with \(0\notin\Delta\). Write \(X_\Delta,Y_\Delta\) for the invertible restrictions to the corresponding Riesz subspaces. On the spectral subspace of \(X\) define
\[
  Wu=\sum_{k\ge0}K^kR X_\Delta^{-k-1}u .
\]
Quasinilpotence ensures convergence in operator norm. Replacing \(K\) by \(A\) gives the identity
\[
 u=\sum_{k\ge0} A^kR X_\Delta^{-k-1}u ,
\]
since \(R=X-A\) and the remainder after \(n\) terms is \(A^nX_\Delta^{-n}u\). Equality of the compressed moments gives \(PWu=Pu\), so \(RWu=Ru\). Shifting the summation index yields \(YW=WX_\Delta\). Integrating the resolvent identity
\[
        (zI-Y)^{-1}W=W(zI-X_\Delta)^{-1}
\]
on a contour separating \(\Delta\) from the rest of the spectrum shows that the range of \(W\) lies in the Riesz subspace of \(Y\) for \(\Delta\).

The symmetric construction gives \(V\) in the opposite direction. As \(Y_\Delta^{-k-1}W=WX_\Delta^{-k-1}\), we have
\[
      VWu=\sum_{k\ge0}A^kR W X_\Delta^{-k-1}u=u .
\]
Likewise \(WV=I\), which proves the claimed similarity.
\end{proof}

\subsection{Preserving the prescribed direction}
\begin{proof}[Proof of Theorem~\ref{thm:detect}\textup{(ii)}]
Let \(F=x\otimes\varphi\) be a prescribed rank-one member of \(\mathcal R_E\). Take \(T_0\) from Theorem~\ref{thm:main} with the requested data. We can impose Corollaries~\ref{cor:gauges} and~\ref{cor:rates} at the same time. If \(E\) is finite-dimensional all \(C_n(T_0)\) are compact, so Theorem~\ref{thm:model} applies with \(T=T_0\).

Suppose now that \(E\) is infinite-dimensional. Write \(\varphi=y^*\) and set \(M=\operatorname{span}\{x,y\}\subseteq E\). The quasinilpotent \(T_0\) cannot be bounded below on a closed subspace \(Y\) of finite codimension. Indeed, if \(\norm{T_0u}\ge c\norm u\) on \(Y\) with \(c>0\), each finite-codimensional intersection
\[
                 \bigcap_{k=0}^{n-1}T_0^{-k}(Y)
\]
contains a unit vector on which \(\norm{T_0^nu}\ge c^n\), a contradiction.

Choose orthonormal \(u_j\in M^\perp\) inductively with \(\norm{T_0u_j}\le2^{-j}\) by excluding the span of \(M\) and the preceding vectors. Then
\[
           E_0=M\oplus\spn\{u_{2j}:j\ge1\}
\]
has infinite dimension and codimension, and \(T_0|_{E_0}\) is Hilbert--Schmidt. Choose a unitary \(U\) fixing \(M\) pointwise and carrying \(E_0\) onto \(E\), by matching orthonormal bases of \(E_0\ominus M\) and \(E\ominus M\), and then of \(E_0^\perp\) and \(E^\perp\). Set \(T=UT_0U^*\). Then \(T|_E\) is compact, and so is every \(PT^n|_E\) for \(n\ge1\). Theorem~\ref{thm:model} supplies a single \(K\) as required.

Finally \(UFU^*=F\), \(Ux=x\) and \(\varphi U=\varphi\). This preserves all the moments and gives unitary equivalence of \(T+\alpha F\) and \(T_0+\alpha F\) for each \(\alpha\). Conjugating any competing compact model by \(U^*\) preserves its singular values, so the estimates of Corollary~\ref{cor:rates} also persist.
\end{proof}

For a fixed quasinilpotent \(T_0\) we can also choose the supporting subspace after specifying several perturbations. Given finitely many finite-rank perturbations, let \(M\) be the sum of their ranges and the ranges of their adjoints. Form \(E_0\) as above. Applying Theorem~\ref{thm:model} on \(E_0\) without conjugating \(T_0\) gives one compact model for every operator in \(\mathcal R_{E_0}\), including all linear combinations of the given perturbations.

\section{Weighted shifts and finite compressions}\label{sec:models}

As before, \(\N=\{0,1,\ldots\}\). Let \((f_i)_{i\ge0}\) be the canonical orthonormal basis of \(\ell^2(\N)\). Inner products are linear in the first argument. In this section \(p\ge1\) denotes an integer block length. Consider a forward shift \(Bf_i=\gamma_i f_{i+1}\) with
\begin{equation}\label{eq:weights}
 \gamma_i=
 \begin{cases}
 1 & \text{if }p\nmid i+1,\\
 \lambda_j & \text{if }i=jp+p-1,
 \end{cases}
 \qquad
 \lambda_j=b\,a_j\exp\!\left(\frac{4}{j+1}\right)
 \quad\text{for all large }j.
\end{equation}
Here \(b>0\), the sequence \((a_j)_{j\ge0}\) is nonincreasing with limit zero, and \(a_j\ge(j+1)^{-1}\). We allow an arbitrary finite initial segment of positive boundary weights \(\lambda_j\). Every product of \(p\) consecutive weights contains exactly one boundary weight, so \(B^p\) is compact. Also \(r(B)=0\). Indeed, for every \(\epsilon>0\) at most a fixed number of factors in a product of successive weights of \(B^p\) exceed \(\epsilon\), uniformly in its starting index and length.

The sequence \(a_j\) will be chosen to accommodate the Taylor coefficients of an arbitrary entire function. The exponential in \eqref{eq:weights} provides a uniform estimate for ratios of products even when \(a_j\) decreases very slowly. The invariant subspaces we need are the coordinate tails, as in the classical examples of Donoghue \cite{Donoghue} and the theory of unicellular weighted shifts \cite{Harrison}.

\begin{lemma}[Cyclic coordinate tails]\label{lem:tail}
Let \(v\ne0\) have first nonzero coordinate \(s\). For every \(l\ge0\),
\[
             \spn\{B^jv:j\ge l\}=\spn\{f_i:i\ge s+l\}.
\]
\end{lemma}
\begin{proof}
It suffices to prove the case \(l=0\) and then apply it to \(B^lv\). Normalize \(v_s=1\), and put \(\Gamma(i,k)=\prod_{a=0}^{k-1}\gamma_{i+a}\), with empty product one. Relative to the basis \((f_{s+n})_{n\ge0}\) of the tail starting at \(s\), form the matrix whose \(n\)-th column is \(B^nv/\Gamma(s,n)\). Its diagonal entries are one and its entry in row \(n+k\), column \(n\), is
\[
 v_{s+k} R(n,k),\qquad
 R(n,k)=\frac{\Gamma(s+n,k)}{\Gamma(s,k)}
       =\frac{\Gamma(s+k,n)}{\Gamma(s,n)} .
\]
We claim that for some \(C_s\) independent of \(n,k\),
\begin{equation}\label{eq:ratio}
            R(n,k)\le C_s(1+\min\{n,k\})^{-3}.
\end{equation}
By symmetry assume \(n\ge k\). Put
\[
 r=\lfloor k/p\rfloor,\qquad u=\lfloor s/p\rfloor,\qquad
 h=\lfloor(s+n)/p\rfloor-u\ge r .
\]
In the quotient \(\Gamma(s+n,k)/\Gamma(s,k)\), the first \(r\) boundary weights have indices \(u+h,\ldots,u+h+r-1\) in the numerator and \(u,\ldots,u+r-1\) in the denominator. Finite changes of positive boundary weights cost at most a fixed factor, since each index occurs at most once on either side. Monotonicity of \(a_j\) gives
\begin{align*}
 \prod_{i=0}^{r-1}\frac{\lambda_{u+h+i}}{\lambda_{u+i}}
 &\le C\exp\!\left(4\sum_{i=0}^{r-1}
 \left(\frac{1}{u+h+i+1}-\frac{1}{u+i+1}\right)\right)\\
 &\le C\exp\!\left(\frac{4r}{r+1}\right)
       \left(1+\frac{r}{u+1}\right)^{-4}.
\end{align*}
Here the sum of the first fractions is at most \(r/(r+1)\), and the sum of the second is at least \(\log(1+r/(u+1))\). Each product contains at most one further boundary weight. The extra numerator is bounded, and the reciprocal of the extra denominator \(\lambda_{u+r}\) is at most \(C_s(1+r)\) by the lower bound on \(a_{u+r}\). Since \(p\) is fixed, this proves \eqref{eq:ratio}.

The entries with \(k>n\) give a Hilbert--Schmidt operator, since
\[
  \sum_{n\ge0}\sum_{k>n}|v_{s+k}R(n,k)|^2
       \le C_s^2\norm v^2\sum_{n\ge0}(1+n)^{-6}.
\]
For \(1\le k\le n\), the norm of the part on the \(k\)-th subdiagonal is at most \(C_s|v_{s+k}|(1+k)^{-3}\), summable in \(k\). On each such subdiagonal the entries crossing a block boundary tend to zero as \(n\to\infty\), since \(\Gamma(s+n,k)\) then contains a boundary weight tending to zero. These entries give a compact operator on each subdiagonal and hence a compact sum. The remaining off-diagonal entries form a bounded operator \(D_0\) acting strictly within the coordinate blocks of length \(p\), with a possibly shorter initial block. Each restriction is strictly triangular, so \(D_0^p=0\).

The matrix is therefore a compact perturbation of the invertible operator \(I+D_0\). The matrix is injective because its unit diagonal and triangularity force the coordinates of any vector in the kernel to vanish successively. Its Fredholm index is zero, so it is surjective. Its columns consequently have dense span in the tail.
\end{proof}

To relate the estimate to the usual criteria for unicellularity, observe that for each fixed \(s\), \eqref{eq:ratio} gives
\[
 \sup_{m\ge0}\sum_{k=0}^m R(m-k,k)
 \le 2C_s\sum_{j\ge0}(1+j)^{-3}<\infty .
\]
This is the product bound in Nikol'ski\u{\i} \cite[(7) and Theorem~3]{Nik}. The corresponding sum of squares is also uniformly bounded, as in Grabiner's criterion \cite[Theorem~1.1]{Grabiner}. The argument above shows how the exponential factor in \eqref{eq:weights} gives the required summability even for very slowly decreasing \(a_j\).

\subsection{The auxiliary operators}
Fix the entire function \(\Omega\) chosen in Section~\ref{sec:zeros}. We use the same \(\Omega\) at every stage. We call a triple \((A,e,\psi)\) on a Hilbert space \(\HH\) a \emph{model of block length \(p\)} if the following conditions hold.
\begin{enumerate}
\item There is a bounded isomorphism \(U:\ell^2(\N)\to\HH\) such that \(A=UBU^{-1}\) for a shift as in \eqref{eq:weights} and \(Uf_0=e\) with \(\norm e=1\).
\item For every sufficiently large multiple \(m\) of \(p\), the images under \(U\) of the coordinate subspaces with indices \(i<m\) and \(i\ge m\) are orthogonal. Such \(m\) are called admissible cuts.
\item The functional \(\psi\in\HH^*\) satisfies \(G_{A,e,\psi}=\Omega\exp g\), where \(g\) is a polynomial with \(g(0)=0\). We call \(g\) the normalized logarithm of \(G_{A,e,\psi}/\Omega\).
\end{enumerate}
Set \(b_i=A^ie\), \(E_m=\operatorname{span}\{b_i:i<m\}\), and for an admissible cut let \(P_m\) be the orthogonal projection onto \(E_m\) and \(a_m=P_m A|_{E_m}\). Since \(E_m^\perp\) is invariant under \(A\), for every polynomial \(q\) we have
\begin{equation}\label{eq:compression}
   q(a_m)=P_m q(A)|_{E_m},\qquad \norm{q(a_m)}\le\norm{q(A)} .
\end{equation}
In particular \(a_m b_{m-1}=0\) and \(a_m b_i=b_{i+1}\) for \(i<m-1\). Let \(l_m\) be the coordinate functional on \(E_m\) taking value one at \(b_{m-1}\) and zero at the other basis vectors. Since \(b_i=\Gamma(0,i)U f_i\),
\begin{equation}\label{eq:cutcost}
          \norm{l_m}\norm{b_m}\le\norm{U^{-1}}\norm U\gamma_{m-1}
                    \longrightarrow0
\end{equation}
along the admissible cuts. This estimate will allow us to prolong the finite orbit without losing control of the functional.

We record how to choose the weights. For a sequence of nonnegative numbers \(\omega_i\) such that \(\omega_i^{1/i}\to0\), set
\begin{equation}\label{eq:envelope}
 a_j=\max\left\{\frac{1}{j+1},\
              \sup_{i\ge\max\{1,j\}}\omega_i^{1/(2i)}\right\}
       \qquad(j\ge0).
\end{equation}
This sequence satisfies all the conditions in \eqref{eq:weights}, and \(\omega_j\le a_j^{2j}\) for \(j\ge1\).

Augat, Martin and Shamovich \cite[Theorem~4.3 and Corollary~4.4]{AMS} realize the Taylor coefficients of an entire function by a compact quasinilpotent operator. For the iteration we need a shift with the particular weights in \eqref{eq:weights}, so that the cyclic tails and the estimates at admissible cuts hold simultaneously.

\begin{lemma}[Realization by a compact weighted shift]\label{lem:start}
Every entire function \(G\) with \(G(0)=1\) can be written as \(G_{A,e,\psi}\) for a shift of block length one as in \eqref{eq:weights}, with \(e=f_0\) and \(\psi\) bounded. In particular, \(G=\Omega\exp g\) gives a model for each polynomial \(g\) with \(g(0)=0\).
\end{lemma}
\begin{proof}
Write \(G(z)=1-\sum_{i\ge0}m_i z^{i+1}\). Apply \eqref{eq:envelope} to \(\omega_i=|m_i|\), and use \eqref{eq:weights} at every index with \(b=p=1\). Set \(A=B\) and \(\psi(f_i)=m_i/\Gamma(0,i)\). Monotonicity gives \(\Gamma(0,i)\ge a_i^i\), so
\[
              |\psi(f_i)|\le a_i^i \qquad(i\ge1).
\]
Since \(a_i\to0\), these coordinates are square summable. The identity \(A^if_0=\Gamma(0,i)f_i\) gives all the required coefficients, and every positive integer is an admissible cut.
\end{proof}

\subsection{A compact operator with the same determinant}\label{sec:compactmodel}
\begin{proof}[Proof of Corollary~\ref{cor:pair}]
Since \(x\) is cyclic for \(T\) and \(\varphi\ne0\), \(G_{T,x,\varphi}\) is nonconstant. Lemma~\ref{lem:start} realizes it as \(G_{B,f_0,\psi}\) for a compact quasinilpotent weighted shift \(B\). Here \(\psi\ne0\) and \(\psi(f_0)=\varphi(x)\). The argument in Section~\ref{sec:similarity} gives an isomorphism \(L\) with \(Lf_0=x\) and \(\varphi L=\psi\). Set \(K=LBL^{-1}\). Then \(G_{K,x,\varphi}=G_{T,x,\varphi}\). Equality of the moments follows from \eqref{eq:G} and equality of the discrete spectra with multiplicities from \eqref{eq:eigen} and Section~\ref{sec:multiplicity}. Zero belongs to both essential spectra.

In a nonzero closed invariant subspace of \(B\), choose a vector whose first nonzero coordinate has the smallest possible index \(s\). The subspace lies in the coordinate tail starting at \(s\), and Lemma~\ref{lem:tail} shows that this vector generates the entire tail. Similarity transfers the chain of tails to \(K\).
\end{proof}

\subsection{An extension preserving the initial moments}
For a finite-dimensional Hilbert space \(K\), we write \([u]_j\) for the vector in \(\ell^2(\N;K)\) with \(u\) in position \(j\) and zero elsewhere. Denote the projection onto that copy of \(K\) by \(Q_j\). Given \(D\ge3\), set
\[
 h=(f_0+f_{D-1})/\sqrt2,\qquad
 hu=([u]_0+[u]_{D-1})/\sqrt2,\qquad \Sigma=Q_{D-1}-Q_0 .
\]
We use \(h\) also for the indicated isometry, so \(h^*v=(v_0+v_{D-1})/\sqrt2\). For an admissible cut \(m\) and \(d>m\) put
\[
 K=E_m\oplus\C^{d-m},\quad a_0=a_m\oplus0,\quad
 \widehat a=I\otimes a_0,\quad \psi_m^0=(\psi|_{E_m})\oplus0 .
\]
Here \(a_0\) denotes the zero extension for the current cut. We identify \(E_m\) with its first summand in \(K\).

\begin{proposition}[Extension with prescribed initial moments]\label{prop:step}
Let \((A,e,\psi)\) be a model, \(0<\xi<1\), and \(r\ge1\) an integer. For arbitrarily large admissible cuts \(m\), there exist integers \(d>m\), \(D\ge3\), a number \(\eps>0\) and a model \((S,he,\widetilde\psi)\) of block length \(d\) on \(\ell^2(\N;K)\) with the following properties.
\begin{enumerate}
\item The operator, its rescaled power and the functional satisfy
\begin{equation}\label{eq:approx}
 \norm{S-\widehat a}<\xi,\qquad
 \norm{S^d/\eps-\Sigma\widehat a}<\xi,\qquad
 \norm{\widetilde\psi-\psi_m^0h^*}<\xi .
\end{equation}
\item Write \(G_{A,e,\psi}=\Omega e^g\) and \(G_{S,he,\widetilde\psi}=\Omega e^{\widetilde g}\). The polynomials \(g,\widetilde g\) agree through degree \(\max\{r,\deg g\}\) at zero and \(\deg\widetilde g>\deg g\). In particular the scalar functions agree through degree \(r\).
\item There are a finite family \(\RR\subset z^d\C[z]\) and \(\mu>0\) such that \(\norm{q(S)}\le1\) for each \(q\in\RR\) and
\begin{equation}\label{eq:reach}
      \max_{q\in\RR}\re\ip{q(S)v}{w}\ge\mu
\end{equation}
whenever \(\norm v,\norm w\le2\) and \(\norm{v_0},\norm{w_{D-1}}\ge1/4\).
\item Every multiple of \(d\) at least \(Dd\) is an admissible cut.
\end{enumerate}
Moreover, given \(R_*>0\) and any function \(M:(0,\infty)\to(0,\infty)\), we may require that for some \(R'>R_*\) and integer \(\nu>\max\{r,\deg g\}\),
\begin{equation}\label{eq:largecoeff}
            \big|[z^\nu]\widetilde g\big|(R')^\nu>M(R').
\end{equation}
Here \([z^\nu]\) denotes coefficient extraction. We assign degree zero to the zero polynomial in degree bounds.
\end{proposition}

The order of the choices is essential. The separation in \eqref{eq:approx} is used for polynomials fixed before the extension. The family \(\RR\) in \eqref{eq:reach} is then selected for the completed model, before its next finite compression. The later tolerances may depend on its positive constant \(\mu\). No uniform lower bound on these constants is required.

\section{A nilpotent matrix of fixed size}\label{sec:matrices}

Fix \(A,e,\psi,\xi,r\) as in Proposition~\ref{prop:step}. The matrix size \(D\) in this section will be fixed before \(m\) and \(d\). We write \(Q_I\) for the projection onto the positions in a set \(I\), with the abbreviations \(Q_{\ge l},Q_{<l}\), and put \(\LL_l=\operatorname{ran}Q_{\ge l}\).

\subsection{Uniform estimates before taking a cut}
For every \(u>0\) there exist \(\rho_u>0\) and \(C_u<\infty\), independent of \(m,d\), such that for \(t\in\B(K)\)
\begin{equation}\label{eq:powers}
  \norm{t-a_0}\le\rho_u\quad\Longrightarrow\quad
             \norm{t^k}\le C_u u^k\quad(k\ge0).
\end{equation}
Indeed choose \(k_0\ge1\) with \(\norm{A^{k_0}}<u^{k_0}/2\). By \eqref{eq:compression} and the inequality
\[
 \norm{X^k-Y^k}\le kM^{k-1}\norm{X-Y}\qquad(\norm X,\norm Y\le M),
\]
we have \(\norm{t^{k_0}}\le u^{k_0}\) if \(\rho_u\) is small enough. Division of \(k\) by \(k_0\) proves \eqref{eq:powers}. For a matrix function \(L(s)=\sum L_k s^k\) analytic near zero, we use \(L(t)=\sum L_k\otimes t^k\). Taking \(u\) smaller than the radius of convergence yields a bound independent of \(m,d\) for \(\norm{L(t)}\). This substitution respects products by absolute convergence.

\begin{lemma}[Multipliers with bounded partial products]\label{lem:multipliers}
For \(L\ge3\) and \(0<\tau\le1/L\) there are \(D\ge3L+3\) and complex numbers \(u_0,\ldots,u_{D-1}\) such that
\begin{gather}
 u_0=-1,\qquad u_{D-1}=1,\qquad |u_i|\le\tau\quad(0<i<D-1),\notag\\
               \prod_{i<D}(1-u_i z)\equiv1\pmod{z^L}.\label{eq:mult}
\end{gather}
Every initial product and its reciprocal are bounded in modulus on \(|z|\le1/2\) by an absolute constant \(C_*\).
\end{lemma}
\begin{proof}
We use the factorization of \cite[Lemma~3.1]{Claude} and order the factors to bound all initial products. Choose an integer \(\nu>2L\tau^{-L}\). Truncate the Taylor series of \((1-z^2)^{-1/\nu}\) before degree \(L\), obtaining \(b_\nu(z)\). By the binomial formula all its nonconstant coefficients are bounded by \(1/\nu\) in modulus. Hence \(|b_\nu-1|<1\) on \(|z|\le1/\tau\) and each factor \(1-\lambda z\) has \(|\lambda|\le\tau\).

Between the two end factors insert \(\nu\) copies of the complete list of factors of \(b_\nu\), followed by enough \(u_i=0\) to ensure the bound on \(D\). The product is \((1-z^2)b_\nu^\nu\), proving \eqref{eq:mult}. On \(|z|\le1/2\), \(|b_\nu-1|\le1/\nu\), so the powers \(b_\nu^j\) and their reciprocals are uniformly bounded for \(0\le j\le\nu\). An incomplete list contributes at most \(L\) factors, each within \(1/(2L)\) of one. The two end factors and their reciprocals are bounded on the same disc.
\end{proof}

Choose \(0<\beta<\xi/32\), set \(\delta=\beta/32\), and use Lemma~\ref{lem:multipliers} with \(\tau=\min\{1/L,\delta/(1+\norm A)\}\). Let \(J\) be the forward shift on \(\C^D\) with \(Jf_{D-1}=0\). Define
\begin{equation}\label{eq:Z}
 Z_0(s)=s\diag(u_i)+\delta J,\quad
 C(s)f_j=\delta^{-j}Z_0(s)^j f_0,\quad
 Z(s)=C(s)\delta J C(s)^{-1}.
\end{equation}
The matrix \(C\) is upper triangular with unit diagonal, so \(C^{-1}\) and \(Z\) have polynomial entries. In particular \(Z^D=0\). The next lemma allows \(d\) to be much larger than \(D\).

\begin{lemma}[Uniform estimates for the coordinate tails]\label{lem:flags}
One can fix \(L,D\) and a bound on \(\norm{t-a_0}\), independent of \(m,d\), such that
\begin{align}
 \norm{Z(t)-Z_0(t)}&<\delta,\label{eq:correct}\\
 \norm{Q_0 C(t)Q_{\ge L}}\norm{C(t)^{-1}}&<1/16,\label{eq:flag1}\\
 \norm{C(t)}\norm{Q_{<L+1} C(t)^{-1} Q_{D-1}}&<1/16.\label{eq:flag2}
\end{align}
Here \(C(t)\) is extended by the identity on \(\LL_D\).
\end{lemma}
\begin{proof}
For \(i\le j\), \(k=j-i\), we have
\begin{align*}
 C(s)_{ij}&=(s/\delta)^k[z^k]\prod_{a=0}^{i}(1-u_a z)^{-1},\\
 (C(s)^{-1})_{ij}&=(s/\delta)^k[z^k]\prod_{a<j}(1-u_a z).
\end{align*}
For the first equality, a term in \(Z_0^j f_0\) ending at position \(i\) makes \(i\) forward moves and \(k\) diagonal moves distributed among positions \(0,\ldots,i\). For the second, expand \(\delta^j f_j=\prod_{a<j}(Z_0(s)-su_a I)f_0\) in the columns of \(C(s)\). Both extracted coefficients have modulus at most \(C_*2^k\).

The matrices \(Z\) and \(Z_0\) agree on \(C f_j\) for \(j<D-1\), hence on the first \(D-1\) coordinate vectors. Since \(Z C f_{D-1}=0\), their difference in the last column is \(-\delta^{1-D}Z_0^D f_0\). Its entry at position \(D-k\), \(1\le k\le D\), equals
\[
             -\delta(s/\delta)^k[z^k]\prod_{a=0}^{D-k}(1-u_a z)^{-1}.
\]
If \(k<L\), the inverse product is congruent modulo \(z^L\) to the product of the omitted \(k-1\) factors, so the entry vanishes.

The numbers \(\beta\) and \(\delta\) have already been fixed. Apply \eqref{eq:powers} with \(u=\delta/8\), obtaining a constant \(C_u\) before choosing \(L\) and \(D\). After substitution, the \(k\)-th upper diagonals of \(C(t)\) and \(C(t)^{-1}\) have norm at most \(C_* C_u4^{-k}\). This follows by taking the supremum of the norms of the blocks along a single diagonal. Thus both norms are bounded independently of \(D,L,m,d\). The last column correction is bounded by \(\delta C_* C_u\sum_{k\ge L}4^{-k}\). The diagonals contributing to the restricted matrices in \eqref{eq:flag1} and \eqref{eq:flag2} have distances at least \(L\) and \(D-1-L\), respectively. Taking \(L\) large proves all three estimates, since \(D\ge3L+3\).
\end{proof}

\subsection{The vector shared by the two copies}
We require the first vector of the new orbit to be \(he\). Define
\begin{equation}\label{eq:V}
                  V(s) f_j=\delta^{-j} Z(s)^j h,\qquad 0\le j<D .
\end{equation}
As \(Z(0)=\delta J\), \(V(0)\) is lower triangular with diagonal \(1/\sqrt2\). The inverse is analytic near zero. Extend \(V(t)\) by the identity on \(\LL_D\). By \eqref{eq:powers}, after reducing the allowed bound on \(\norm{t-a_0}\), there is \(C_V\ge1\) independent of \(m,d\) such that \(\norm{V(t)},\norm{V(t)^{-1}}\le C_V\).

Since \(ZV=V\delta J\), the matrix \(C^{-1}V\) commutes with \(J\). Every matrix commuting with \(J\) is lower triangular, as follows by applying it to \(f_j=J^jf_0\). The same holds for its inverse wherever defined. After substitution both matrices preserve all the corresponding tails, whence
\begin{equation}\label{eq:tails}
                  V(t)\LL_l=C(t)\LL_l\quad(0\le l\le D).
\end{equation}

Let \(W f_j=w_j f_{j+1}\) be a shift with
\begin{equation}\label{eq:w}
 \begin{aligned}
 w_j&=\delta\quad (j<D-1), & w_{D-1}&=b_0,\\
 0&<b_0<\beta/C_V, & 0&<w_j\le\beta\quad (j\ge D).
 \end{aligned}
\end{equation}
Fix \(b_0\) now and leave the weights for \(j\ge D\) free. Put
\[
                     Y=V(t)(W\otimes I_K)V(t)^{-1}.
\]
Its compression to the first \(D\) positions is \(Z(t)\). The map from those positions into the tail has norm at most \(b_0 C_V\), and the restriction to the tail has norm at most \(\beta\). Since \(|u_i|\norm t\le\delta\) at interior positions when \(\norm{t-a_0}<1\), \eqref{eq:correct} gives
\begin{equation}\label{eq:Y}
     \norm{Y-\Sigma\widehat a}
          \le 3\delta+\norm{t-a_0}+b_0 C_V+\beta<\xi
\end{equation}
provided also that \(\norm{t-a_0}<\xi/8\).

\section{Interpolation of the scalar resolvent}\label{sec:interpolation}

We now construct \(S\) with \(S^d=\eps Y\) and prove Proposition~\ref{prop:step}. With \(D,V,\delta,\beta,b_0\) fixed, we first determine a polynomial in two variables. We then choose the cut \(m\), the scale \(\eta\) in \(\eps=\eta\rho^d\), the radius \(R'\), the length \(d\) and finally the remaining weights. Increasing \(d\) after fixing \(R'\) gives \eqref{eq:largecoeff}.

\subsection{A polynomial determined by the change of basis}
For \(0\le j<D\) set \(p_j(s)=h^*Z(s)^jh\), and for \(j\ge D\) set \(p_j=0\). Define
\[
 P(s,v)=\sum_{j<D}p_j(s)v^j,\qquad P(0,v)=1+(\delta v)^{D-1}/2 .
\]
The last equality follows from \(Z(0)=\delta J\). Choose \(R>0\) small enough that \(|P-1|<1/2\) for \(|s|\le R\), \(|v|\le4/\beta\). Let \(\Xi(s,v)\) be the truncation through degree \(J_0\ge D\) in \(v\) of the logarithm of \(P\) vanishing at \(v=0\). Write
\begin{equation}\label{eq:Pj}
          \exp \Xi(s,v)=\sum_{j\ge0}P_j(s)v^j,\qquad
          P_j(s)=\sum_{k\ge0}P_{jk}s^k .
\end{equation}
Then \(P_j=p_j\) for \(j\le J_0\). For \(c=\max(1,\deg Z)\), where the degree is the largest degree of an entry, both \(P_j\) and \([v^j]\Xi\) have degree at most \(cj\) in \(s\). Indeed this bound holds for \(p_j\), and the degrees add in each product contributing to a coefficient of the formal logarithm or exponential. Thus \(\Xi\) is a polynomial in two variables.

The logarithm of \(P\) is bounded on the chosen polydisc. Cauchy's estimate in \(v\) bounds all its truncations uniformly on \(|s|\le R\), \(|v|\le2/\beta\). Applying Cauchy's estimate to \(\exp \Xi\) and using \eqref{eq:powers} with \(u=R/2\), we obtain
\begin{equation}\label{eq:Pbound}
       |P_{jk}|\le C_1(\beta/2)^jR^{-k},\qquad
       \norm{P_j(t)}\le C_2(\beta/2)^j
\end{equation}
with constants independent of \(J_0,m,d\).

For provisional weights \(w_j^0\) use \eqref{eq:w} with \(w_j^0=\beta\) for \(j\ge D\). Set \(W_j^0=\prod_{i<j}w_i^0\). Then \(W_j^0=\delta^{D-1}b_0\beta^{j-D}\) for \(j\ge D\). Put \(\kappa=\xi/(8C_V)\) and fix \(J_0\) so large that
\begin{equation}\label{eq:J0}
       (\norm\psi+1)\sum_{j>J_0} C_2(\beta/2)^j/W_j^0<\kappa .
\end{equation}
The polynomial \(\Xi\), including all its degrees, is now fixed independently of the cut size \(m\) and the new block length \(d\). This independence is what permits the later degree separation and coefficient growth.

\subsection{Prolonging the finite orbit}
Choose \(0<\rho<\min(1,R/2,\xi/8)\) small enough that all preceding applications of \eqref{eq:powers} hold when \(\norm{t-a_0}\le\rho\). Write \(m_i=\psi(A^i e)\). For an admissible cut \(m\) and any \(d>m\), let \(g_0,\ldots,g_{d-m-1}\) be the standard basis of the extra summand of \(K\), with \(g_{d-m}=0\). Define
\[
 t u=a_m u+\rho\frac{l_m(u)}{\norm{l_m}}g_0\quad(u\in E_m),\qquad
 t g_i=\rho g_{i+1}\quad(0\le i<d-m).
\]
Then \(\norm{t-a_0}=\rho\), \(t^d=0\), and a cyclic basis is given by
\begin{equation}\label{eq:basis}
 t^i e=b_i\quad(i<m),\qquad
 t^i e=\frac{\rho^{i-m+1}}{\norm{l_m}}g_{i-m}\quad(m\le i<d).
\end{equation}
Let \(\chi(t^ie)=m_i\) for \(0\le i<d\). Since \(m_{m+j}=\psi(A^j b_m)\), we have
\begin{equation}\label{eq:chi}
 \norm{\chi-\psi_m^0}
 \le\frac{\norm\psi\norm{l_m}\norm{b_m}}{\rho}
              \sum_{j\ge0}\rho^{-j}\norm{A^j}<\xi/4
\end{equation}
for all sufficiently large admissible \(m\), by \eqref{eq:cutcost} and \(r(A)=0\). We now fix such an \(m\). The bound is uniform in \(d>m\).

By \eqref{eq:basis} there is a constant \(C_m\), independent of \(d\), such that every \(f\in K^*\) satisfies
\begin{equation}\label{eq:cost}
             \norm f\le C_m\sum_{0\le i<d}\rho^{-i}|f(t^ie)|.
\end{equation}
Indeed, the first \(m\) coordinate functionals are fixed and the remaining ones have norms \(\norm{l_m}\rho^{m-1-i}\). In particular, the last coordinate functional \(\ell_d\) in this basis satisfies \(\norm{\ell_d}\le C_m\rho^{-d}\).

\subsection{Prescribing the new entire function}
Set \(\eps=\eta\rho^d\), with \(\eta>0\) to be made small before \(d\) is fixed. For weights as in \eqref{eq:w}, let \(W_j=\prod_{i<j}w_i\) and put
\[
 B_t=I\otimes t+\eps W\otimes(e\otimes\ell_d),\qquad
 S=V(t)B_t V(t)^{-1}.
\]
Since \(V(t)\) commutes with \(I\otimes t\) and \(V(t)[e]_0=he\),
\begin{align}
 \norm{S-\widehat a}&\le\rho+C_V^2\eta\beta C_m,\label{eq:S}\\
 B_t^{dj+i}[e]_0&=\eps^jW_j[t^ie]_j\quad(0\le i<d),\label{eq:orbit}\\
 B_t^d&=\eps W\otimes I_K,\qquad S^d=\eps Y.\label{eq:powerS}
\end{align}
For \eqref{eq:powerS}, exactly one move from one position to the next occurs in \(d\) successive applications of \(B_t\) to any \([t^ie]_j\). We take \(\eta\) small enough that the right side of \eqref{eq:S} is less than \(\xi\). Equation \eqref{eq:Y} supplies the second estimate in \eqref{eq:approx}.

Write \(G=G_{A,e,\psi}=\Omega\exp g\). Take \(d\) subject to
\begin{equation}\label{eq:dlarge}
        d>m,\qquad d>cJ_0+\max\{r,\deg g\},
\end{equation}
and put
\begin{equation}\label{eq:newG}
 \widetilde G(z)=G(z)\exp\Xi(z^{-1},\eps z^d)
                =1-\sum_{n\ge0}\widetilde m_n z^{n+1}.
\end{equation}
The terms from the \(j\)-th power of \(v\) in \(\Xi\), \(1\le j\le J_0\), have degrees between \(dj-cj\) and \(dj\) after substitution. By \eqref{eq:dlarge}, \(dj-cj>d(j-1)\) for \(1\le j\le J_0\). Thus these intervals are disjoint and lie above both \(r\) and \(\deg g\). In particular, coefficients from different powers of \(v\) cannot cancel. It follows that \(\widetilde g(z)=g(z)+\Xi(z^{-1},\eps z^d)\) is a polynomial. Since \(P(0,v)=1+(\delta v)^{D-1}/2\) and \(J_0\ge D\), we have
\begin{equation}\label{eq:special}
 \nu=d(D-1),\qquad [z^\nu]\widetilde g=
 \eps^{D-1}[v^{D-1}]\Xi(0,v)=\tfrac12(\delta\eps)^{D-1}.
\end{equation}
This proves the required agreement and strict degree increase. It also identifies a coefficient that will persist in the limit.

We seek \(\widetilde\psi=\Phi V(t)^{-1}\) with \(\Phi([u]_j)=\Phi_j(u)\). By \eqref{eq:orbit} the required values are
\begin{equation}\label{eq:Phi}
        \Phi_j(t^ie)=\eps^{-j}\widetilde m_{dj+i}/W_j
                       \qquad(0\le i<d).
\end{equation}
The functional \((\chi h^*)V(t)\) has component \(\delta^{-j}\chi p_j(t)\) in position \(j<D\), by \eqref{eq:V}, and zero in every position \(j\ge D\). This explains the choice of \(P(s,v)\). We must control the difference between these components and \eqref{eq:Phi} in a norm that is summable in \(j\).

\begin{lemma}[Interpolation with a bounded functional]\label{lem:interpolation}
Let \(\Phi_j^0\) denote \eqref{eq:Phi} with \(W_j^0\) in place of \(W_j\). For all sufficiently small \(\eta>0\) and then all sufficiently large \(d\),
\begin{equation}\label{eq:central}
          \sum_{j\ge0}\left\|\Phi_j^0-\frac{\chi P_j(t)}{W_j^0}\right\|<\kappa .
\end{equation}
\end{lemma}
\begin{proof}
We separate the contribution from the current block from those of the earlier and later blocks. The factor \(\rho^d\) in \(\eps\) cancels the cost of passing between blocks in \eqref{eq:cost}. After this cancellation one error is small with \(\eta\), and the other two tend to zero with \(d\) for that fixed \(\eta\).

Extend the sequence of moments by \(m_{-1}=-1\) and \(m_n=0\) for \(n<-1\). Then \(G(z)=-\sum_{n\ge-1}m_nz^{n+1}\). Using \eqref{eq:Pj}, \eqref{eq:newG} and \(t^d=0\), we obtain
\begin{align*}
 \Delta_{ji}
   &:=\eps^{-j}\widetilde m_{dj+i}-\chi(P_j(t)t^ie)\\
   &=\sum_{l,k\ge0}P_{lk}\eps^{l-j}m_{(j-l)d+i+k}
       -\sum_{i+k<d}P_{jk}m_{i+k}.
\end{align*}
For fixed \(j,i\), the first sum is finite because \(k\le cl\) implies \((j-l)d+i+k\le jd+i-(d-c)l\), which is less than \(-1\) for all sufficiently large \(l\). The term of index \(-1\) accounts for the constant coefficient of \(G\).

Since \((W_j^0)^{-1}\le C_W\beta^{-j}\) with \(C_W\) independent of \(d,\eta\), it suffices by \eqref{eq:cost} to make \(\sum_{j\ge0,\,0\le i<d}\beta^{-j}\rho^{-i}|\Delta_{ji}|\) smaller than \(\kappa/(C_m C_W)\). Put
\[
 \begin{aligned}
 a_{lk}&=\beta^{-l}|P_{lk}|\rho^k, & A_*&=\sum_{l,k\ge0}a_{lk},\\
 u_n&=\rho^{-n}|m_n|, & U_*&=\sum_{n\ge-1}u_n,\qquad U_s=\sum_{n\ge s}u_n .
 \end{aligned}
\]
Set \(u_n=0\) for \(n<-1\). We have \(A_*<\infty\) by \eqref{eq:Pbound} and \(\rho<R/2\). Since \(G\) is entire, \(U_*<\infty\) and, for every \(0<\omega<1\), \(U_s\le C_\omega\omega^s\) for \(s\ge0\). The choice \(\eps=\eta\rho^d\) gives the exact identity
\[
 \beta^{-j}\rho^{-i}|P_{lk}|\eps^{l-j}|m_{(j-l)d+i+k}|
           =a_{lk}(\eta\beta)^{l-j}u_{(j-l)d+i+k}.
\]

When \(l=j\), cancellation leaves only \(i+k\ge d\), whose sum over \(i\) contributes at most \(U_d\) for fixed \(j,k\). When \(l>j\), the sum of the \(u\)-terms over \(i\) is at most \(U_*\), and for fixed \(l,k\) the factors \((\eta\beta)^{l-j}\) sum to at most \(\eta\beta/(1-\eta\beta)\) if \(\eta\beta<1\). When \(l<j\), put \(s=j-l\). The index of \(u\) is at least \(sd\). It follows that
\begin{equation}\label{eq:three}
 \sum_{j\ge0}\sum_{i<d}\beta^{-j}\rho^{-i}|\Delta_{ji}|
 \le A_*\left(U_d+U_*\frac{\eta\beta}{1-\eta\beta}
              +\sum_{s\ge1}(\eta\beta)^{-s}U_{sd}\right).
\end{equation}
Choose \(\eta\) first to make the middle term sufficiently small. With \(\eta\) fixed, the last sum is bounded by \(C_\omega\sum_{s\ge1}(\omega^d/(\eta\beta))^{s}\) for \(d\) large. This and \(U_d\) tend to zero, proving \eqref{eq:central}.
\end{proof}

\subsection{From the provisional weights to a compact power}
First fix \(\eta>0\) small enough for Lemma~\ref{lem:interpolation} and \eqref{eq:S}. Choose \(R'>\max\{R_*,2/\rho\}\). By \eqref{eq:special},
\[
 \big|[z^\nu]\widetilde g\big|(R')^\nu
   =\tfrac12(\delta\eta)^{D-1}(\rho R')^{d(D-1)}.
\]
All quantities on the right except \(d\) are fixed. Thus we can choose \(d\) large enough for \eqref{eq:largecoeff}, \eqref{eq:dlarge} and Lemma~\ref{lem:interpolation} simultaneously.

Since \(P_j=p_j\) up to \(J_0\), \(W_j^0=\delta^j\) for \(j<D\), and \(p_j=0\) for \(j\ge D\), \eqref{eq:J0} and \eqref{eq:central} imply
\begin{equation}\label{eq:Phi0}
                 \norm{\Phi^0-(\chi h^*)V(t)}<2\kappa .
\end{equation}
Here \(\Phi^0\) is the functional with components \(\Phi_j^0\). In particular the sum of their norms is finite. We used \(\norm\chi\le\norm\psi+1\) and the fact that the sum of the component norms bounds the norm of the functional.

We now adjust the tail to the coefficients of \(\widetilde G\). Set \(\omega_j=\norm{\Phi_j^0}\). By \eqref{eq:cost}, \eqref{eq:Phi} and the bound on \(1/W_j^0\),
\[
 \omega_j\le C_m C_W(\eps\beta)^{-j}
                 \sum_{i=0}^{d-1}\rho^{-i}|\widetilde m_{dj+i}|.
\]
As \(d,\eps\) are now fixed and \(\widetilde G\) is entire, \(\omega_j^{1/j}\to0\). Indeed, for every \(0<q<1\), Cauchy's estimate gives \(|\widetilde m_l|\le C_q q^l\) and hence \(\limsup_j \omega_j^{1/j}\le q^d/(\eps\beta)\).

Take \(a_j\) from \eqref{eq:envelope} for this sequence. Choose \(N_0\ge D\) so large that \(a_j\le1/2\) and \(a_j e^{4/(j+1)}\le1\) for \(j\ge N_0\), and \(2^{1-N_0}<\kappa\). Put
\[
       w_j=w_j^0\quad(j<N_0),\qquad
       w_j=\beta a_j e^{4/(j+1)}\quad(j\ge N_0).
\]
These weights satisfy \eqref{eq:w}. For \(j\ge N_0\), monotonicity gives
\[
  1\le\frac{W_j^0}{W_j}\le a_j^{-(j-N_0)},\qquad
  \norm{\Phi_j}=\frac{W_j^0}{W_j}\omega_j\le a_j^{j+N_0}\le 2^{-j}.
\]
The components agree before \(N_0\), and afterwards \(\Phi_j=(W_j^0/W_j)\Phi_j^0\). Since
\[
 \norm{\Phi_j-\Phi_j^0}
 =\left(\frac{W_j^0}{W_j}-1\right)\omega_j
 \le\frac{W_j^0}{W_j}\omega_j\qquad(j\ge N_0),
\]
we obtain \(\sum_j\norm{\Phi_j-\Phi_j^0}\le\sum_{j\ge N_0}2^{-j}<\kappa\). The resulting functional \(\widetilde\psi=\Phi V(t)^{-1}\) satisfies, by \eqref{eq:Phi0} and \eqref{eq:chi},
\[
                \norm{\widetilde\psi-\psi_m^0h^*}
                 \le3\kappa C_V+\xi/4<\xi .
\]

Define \(U' f_{dj+i}=V(t)[t^ie]_j\) for \(i<d\). This is a bounded isomorphism, since it is the orthogonal sum of identical finite-dimensional changes of basis followed by \(V(t)\). In these coordinates \(S\) is the shift of block length \(d\) with internal weights one and boundary weights \(\eps w_j\). Thus \(S\) is quasinilpotent, \(S^d\) is compact and \(U'f_0=he\). Since \(V(t)\) acts as the identity beyond the first \(D\) positions and preserves their sum, every multiple of \(d\) at least \(Dd\) is an admissible cut. Equations \eqref{eq:orbit} and \eqref{eq:Phi} show that \(G_{S,he,\widetilde\psi}=\widetilde G\).

\begin{proof}[Completion of the proof of Proposition~\ref{prop:step}]
It remains to construct the finite family in \eqref{eq:reach}. Suppose that \(\norm v\le2\) and \(\norm{v_0}\ge1/4\). Then \(v\notin V(t)\LL_L\). Otherwise \eqref{eq:tails} would give \(v=C(t)Q_{\ge L}C(t)^{-1}v\) and \(\norm{v_0}<\norm v/16\) by \eqref{eq:flag1}. The first nonzero coordinate \(s\) of \((U')^{-1}v\) is therefore less than \(Ld\). Lemma~\ref{lem:tail} gives
\[
           \spn\{S^jv:j\ge d\}\supset V(t)\LL_{L+1},
\]
since \(s+d<(L+1)d\).

For \(\norm w\le2\), \(\norm{w_{D-1}}\ge1/4\), let \(y=[w_{D-1}/\norm{w_{D-1}}]_{D-1}\). By \eqref{eq:flag2} and \eqref{eq:tails}, the vector
\[
              y'=C(t)Q_{\ge L+1}C(t)^{-1}y\in V(t)\LL_{L+1}
\]
satisfies \(\norm{y'-y}<1/16\). Hence \(\re\ip{y'}w\ge1/4-2/16>0\). There is a polynomial \(q\in z^d\C[z]\) with \(\re\ip{q(S)v}w>0\). Dividing by \(\norm{q(S)}\) gives a polynomial with the same positivity and operator norm one.

The set of pairs in \eqref{eq:reach} is weakly compact, since the two coordinate projections have finite rank. For each such polynomial, \(q(S)\) is compact as a multiple of \(S^d\). A compact operator takes bounded weakly convergent nets to norm-convergent nets. Pairing the resulting norm limit with a bounded weakly convergent second variable shows that \((v,w)\mapsto\re\ip{q(S)v}w\) is jointly weakly continuous on this set. The open sets on which these functions are positive have a finite subcover. The maximum of the corresponding functions has a positive minimum \(\mu\), which proves \eqref{eq:reach}.
\end{proof}

\section{The limit operator}\label{sec:limit}

\subsection{Acting separately on the distinguished copies}
Let \(\F\subset z^2\C[z]\) be finite and \(\theta>0\). For a model \((A,e,\psi)\), apply Proposition~\ref{prop:step} with \(\xi\) sufficiently small that
\begin{equation}\label{eq:propagate}
             \norm{q(S)-q(\widehat a)}<\theta\qquad(q\in\F).
\end{equation}
We can also require that, for every pair \(q_\pm(z)=z^2p_\pm(z)\) in \(\F\), there exists \(Q\in z^2\C[z]\) satisfying
\begin{equation}\label{eq:split}
     \norm{Q(S)-Q_0 q_-(\widehat a)-Q_{D-1}q_+(\widehat a)}<\theta .
\end{equation}
Indeed, as in the separation argument of \cite[Lemma~3.2]{Claude}, use \(Y=S^d/\eps\) and set
\[
 Q(S)=\tfrac12 p_-(S)(Y^2-SY)+\tfrac12 p_+(S)(Y^2+SY).
\]
Replacing \((S,Y)\) by \((\widehat a,\Sigma\widehat a)\) gives exactly the target in \eqref{eq:split}, since \(\Sigma\) commutes with \(\widehat a\) and \((\Sigma^2-\Sigma)/2=Q_0\), \((\Sigma^2+\Sigma)/2=Q_{D-1}\). The expressions in two variables are fixed before applying the proposition. On bounded balls their differences are bounded by a constant times the sum of the differences in the two arguments, independently of dimension. This follows by telescoping each monomial. Thus \eqref{eq:approx} gives both requirements. Large coefficients of the resulting one-variable polynomial \(Q\) affect only later choices of tolerance.

\subsection{Starting and iterating the construction}
Fix the data of Theorem~\ref{thm:main} and the gauges in Corollary~\ref{cor:gauges}. Adjoin the functions \(t\mapsto t^m\), \(m=1,2,\ldots\), to this sequence and denote the enlarged sequence again by \((h_k)_{k\ge1}\). Use the function \(\Omega\) chosen in Section~\ref{sec:zeros}. Put \(c_0=\varphi(x)\) and \(c_{N+1}=1\). The last choice ensures that the limiting functional is nonzero even if all the prescribed moments vanish. Let \(q_0\) be the Taylor polynomial through degree \(N+2\) of the logarithm of
\[
            \frac{1-\sum_{j=0}^{N+1}c_j z^{j+1}}{\Omega(z)}
\]
near zero, with the logarithm chosen to vanish there. Set \(g^{(0)}(z)=q_0(z)+z^{N+3}\). Then
\[
 G_0(z)=\Omega(z)\exp g^{(0)}(z)
       =1-\sum_{j=0}^{N+1}c_j z^{j+1}+O(z^{N+3}).
\]
Apply Lemma~\ref{lem:start} to obtain the initial model \((A_0,e_0,\psi_0)\) for \(G_0\). Set \(\F_0=\{0\}\).

We shall also keep track of the Nevanlinna characteristic of an entire function \(f\). With \(\log^+ u=\max\{0,\log u\}\) for \(u>0\) and \(\log^+0=0\), put
\[
 \Nev(t,f)=\av_{|z|=t}\log^+|f(z)|
        =\frac{1}{2\pi}\int_0^{2\pi}\log^+|f(te^{i\theta})|\,d\theta .
\]
This is nondecreasing in \(t\) by subharmonicity. Start with \(R_0=1\).

Inductively let \((A_n,e_n,\psi_n)\) be the model on \(\HH_n\), and write \(G_n=G_{A_n,e_n,\psi_n}=\Omega\exp g^{(n)}\). We denote the cut selected in passing to level \(n+1\) by \(K_n\subset\HH_n\), and its compression by \(t_n\). We take \(\dim K_n>n\) and, for \(n\ge1\), require the cut to include the first \(D\) positions used in creating \(A_n\). This is possible by Proposition~\ref{prop:step}. The map \(u\mapsto hu\) then gives an isometric inclusion of \(K_n\) into \(K_{n+1}\), where \(h\) is the isometry for the step from level \(n\) to \(n+1\). All \(e_n\) are identified with the same unit vector \(e\).

Once \(A_n\) is given, choose \(k_n\ge1\) such that \(\norm{A_n^{k_n}}<2^{-nk_n}/2\). Choose
\[
        0<\theta_{n+1}\le 2^{-n-6}\min\{1,\mu_1,\ldots,\mu_n\},
\]
using \(1\) for the minimum at \(n=0\). Apply Proposition~\ref{prop:step} with \(r=\max\{N+2,\deg g^{(n)}\}\) and \(\xi<\theta_{n+1}\). Choose \(\xi\) small enough to ensure \eqref{eq:propagate} and \eqref{eq:split} for \(\F_n\) with tolerance \(\theta_{n+1}\), and also
\begin{equation}\label{eq:powerprop}
 \norm{A_{n+1}^{k_i}-(\widehat{t_n})^{k_i}}
                 <2^{-(n-i+2)}2^{-ik_i}\qquad(0\le i\le n).
\end{equation}
Here \(\widehat{t_n}\) is the repetition of the zero extension of \(t_n\) at this step. Only finitely many powers are involved.

At the step producing level \(j=n+1\), we need enough eigenvalues of modulus greater than \(1/(2R_j)\) to offset the smallness of each \(h_k(1/(2R_j))\) for \(k\le j\). Passing from an integrated count to an ordinary count will cost a logarithmic factor. We therefore put
\begin{equation}\label{eq:gaugetarget}
 L_j(t)=1+\Nev(2t,\Omega)+(2t)^j+
       \max_{1\le k\le j}\frac{\log^2(2+t)}{h_k(1/(2t))}
       \qquad(t>0).
\end{equation}
Apply \eqref{eq:largecoeff} with \(R_*=\max\{2R_{j-1},j\}\) and \(M(t)=8jL_j(t)\). This is possible however small the gauges are, since the radius in Proposition~\ref{prop:step} is fixed before the new block length is chosen. We obtain \(R_j>R_*\) and an integer \(\nu_j>\max\{N+2,\deg g^{(j-1)}\}\) with
\begin{equation}\label{eq:intervalchoice}
 \zeta_j=[z^{\nu_j}]g^{(j)},\qquad
 |\zeta_j| R_j^{\nu_j}>8j L_j(R_j).
\end{equation}
The agreement in Proposition~\ref{prop:step} ensures that no subsequent step changes this coefficient.

Let \(\RR_{n+1},\mu_{n+1}\) be furnished by \eqref{eq:reach}, and take \(\F_{n+1}\) to be the union of \(\F_n\), \(\RR_{n+1}\) and the polynomials \(Q\) in \eqref{eq:split} for all ordered pairs in \(\F_n\). It is a finite subset of \(z^2\C[z]\) containing zero.

For \(q\in\F_n\), \(q(\widehat{t_n})\) is a direct sum of copies of \(q(t_n)\) extended by zero, since \(q(0)=0\). The norm of the target in \eqref{eq:split} is the larger of the two norms. Thus \eqref{eq:compression}, \eqref{eq:propagate} and \eqref{eq:split} give the first estimate below by induction. Summing \eqref{eq:powerprop} gives the second, since \(\sum_{n\ge i}2^{-(n-i+2)}=1/2\).
\begin{equation}\label{eq:bounds}
 \max_{q\in\F_n}\norm{q(A_n)}\le1+\sum_{j=1}^n\theta_j<2,\qquad
           \norm{A_j^{k_i}}\le2^{-ik_i}\quad(j\ge i).
\end{equation}
Moreover \(\sup_n(\norm{A_n}+\norm{\psi_n})<\infty\) by \eqref{eq:approx}.

\subsection{The operator and the functional}
Let \(\HH\) be the completion of the increasing union of the \(K_n\), and \(\Pi_n\) the orthogonal projection of \(\HH\) onto \(K_n\). This is a separable infinite-dimensional Hilbert space. For \(u\in K_n\), identifying vectors under the inclusions, we have
\[
 \norm{t_{n+1}u-t_nu}\le\theta_{n+1}\norm u,\qquad
 |\psi_{n+1}(u)-\psi_n(u)|\le\theta_{n+1}\norm u .
\]
Indeed \(\widehat{t_n}hu=h t_nu\) and both vectors belong to the next cut, so \eqref{eq:approx} gives the inequalities after compression. The summability of the tolerances gives convergence on the union. By uniform boundedness and density, \(t_n\Pi_n\) converges strongly on \(\HH\) to an operator \(T_0\), and \((\psi_n|_{K_n})\Pi_n\) converges pointwise to a bounded functional \(\psi\). For each fixed \(i\), \eqref{eq:compression} gives \(\norm{t_n^{k_i}}\le\norm{A_n^{k_i}}\le2^{-ik_i}\) for \(n\ge i\). Uniform boundedness permits passage to the strong limit in this fixed power, yielding \(\norm{T_0^{k_i}}\le2^{-ik_i}\). Since \(r(T_0)\le\norm{T_0^{k_i}}^{1/k_i}\le2^{-i}\), we obtain \(r(T_0)=0\).

For \(q\in\F_n\) the inclusion \(\F_n\subset\F_j\) for \(j\ge n\) allows us to iterate \eqref{eq:propagate} on vectors from \(K_n\). As in the preceding estimate, compression commutes with polynomial evaluation at each admissible cut. Passing to the strong limit for this fixed polynomial gives
\begin{equation}\label{eq:transfer}
 \norm{q(T_0)}\le2,\qquad
 \norm{q(T_0)u-q(t_n)u}\le\norm u\sum_{j>n}\theta_j\quad(u\in K_n).
\end{equation}
The bounds are uniform over \(q\in\F_n\).

\subsection{Preservation of the prescribed zeros}
For each fixed \(l\ge0\), when \(\dim K_n>l\) the cut contains the initial orbit up to \(A_n^l e_n\), so \(A_n^le_n=t_n^le\). Thus
\[
                    \psi_n(A_n^l e_n)\longrightarrow\psi(T_0^le)
\]
by strong convergence and the uniform bound on the functionals. Given \(s>0\), choose \(i\) with \(s2^{-i}<1/2\). Write \(l=qk_i+a\), \(0\le a<k_i\). For \(n\ge i\), \eqref{eq:bounds} gives
\[
 s^l\norm{A_n^l}\le (s2^{-i})^{qk_i}
                  (1+s\sup_j\norm{A_j})^{k_i}.
\]
The right side is summable in \(l\). Consequently \(G_n\to G:=G_{T_0,e,\psi}\) locally uniformly.

To preserve multiplicities we must exclude new zeros even at the zeros of \(\Omega\). Choose arbitrarily large circles centered at zero on which \(\Omega\) does not vanish. On each such circle \(G_n/\Omega=\exp g^{(n)}\) is uniformly Cauchy. The maximum principle applied to differences gives the same conclusion on the whole disc. The quotients thus converge locally uniformly to an entire function that equals one at zero. Each quotient is zero-free, and its limit has value one at zero, so the identically zero alternative in Hurwitz's theorem is excluded. The limit is therefore zero-free. Taking its normalized entire logarithm \(g\) gives
\begin{equation}\label{eq:limitG}
                G=\Omega e^g,\qquad g(0)=0 .
\end{equation}
Near zero we can take all the logarithms on the same branch for sufficiently large \(n\), since the quotients converge uniformly there and equal one at zero. Thus the Taylor coefficients of \(g^{(n)}\) converge to those of \(g\). In particular,
\begin{equation}\label{eq:retained}
 [z^{\nu_j}]g=\zeta_j\quad(j\ge1),\qquad
 \nu_{j+1}>\deg g^{(j)}\ge\nu_j .
\end{equation}
Hence \(g\) is not a polynomial. Agreement of the first \(N+2\) coefficients of positive degree with those of \(G_0\) gives
\begin{equation}\label{eq:jets}
                 \psi(T_0^j e)=c_j\qquad(0\le j\le N+1).
\end{equation}
In particular, \(\psi\ne0\).

\subsection{Every nonzero vector is cyclic}
For \(v,w\in K_j\) put
\[
        f_j(v,w)=\max_{q\in\F_j}\re\ip{q(t_j)v}{w}\ge0 .
\]
In the inclusion \(K_j\subset K_{j+1}\), define \(R_{j+1,-}\) and \(R_{j+1,+}\) from \(K_{j+1}\) to \(K_j\) by extracting positions \(0\) and \(D-1\), respectively, projecting onto the old summand \(K_j\) in that position, and multiplying by \(\sqrt2\). Both maps fix the embedded copy of \(K_j\), and
\begin{equation}\label{eq:mean}
             \tfrac12\sum_{\pm}\norm{R_{j+1,\pm}v}^2\le\norm v^2 .
\end{equation}
Choose the two maximizers at level \(j\) independently. Compressing \eqref{eq:split} to \(K_{j+1}\) gives
\begin{equation}\label{eq:rec}
 f_{j+1}(v,w)\ge \tfrac12\sum_{\pm}
      f_j(R_{j+1,\pm}v,R_{j+1,\pm}w)-\theta_{j+1}\norm v\norm w .
\end{equation}
The factor \(1/2\) accounts for the two factors \(\sqrt2\). The extra summands make no contribution because the polynomials vanish at zero.

Fix unit vectors \(u,y\in\HH\). Take \(n\ge1\) so large that, with \(a=\Pi_{n-1}u\) and \(b=\Pi_{n-1}y\), both \(\norm{u-a}\) and \(\norm{y-b}\) are less than \(1/8\). For any \(M\ge n\), start with \(v_M=\Pi_Mu\) and \(w_M=\Pi_My\). For \(j=M,\ldots,n+1\), choose independent uniform signs \(\sigma_j\) and put
\[
            v_{j-1}=R_{j,\sigma_j}v_j,\qquad
            w_{j-1}=R_{j,\sigma_j}w_j .
\]
Both vectors use the same sign. By \eqref{eq:mean}, \(\E\norm{v_j}^2\le1\) and \(\E\norm{w_j}^2\le1\). Since \(a,b\) are fixed by every map used here, applying the same estimate to differences gives
\[
        \E\norm{v_n-a}^2<1/64,\qquad \E\norm{w_n-b}^2<1/64.
\]
Markov's inequality and the union bound show that with probability at least \(1/2\) both differences have norm less than \(1/4\). On this event \(\norm{v_n},\norm{w_n}\le2\). Here \(D\) is the block parameter from the step that produced level \(n\). In that step, the embedded \(a\) has \(a/\sqrt2\) in position \(0\), and the embedded \(b\) has \(b/\sqrt2\) in position \(D-1\). Since \(\norm a,\norm b>7/8\), it follows that
\[
 \min\{\norm{Q_0v_n},\norm{Q_{D-1}w_n}\}
       \ge \frac{7}{8\sqrt2}-\frac14>\frac14 .
\]
By \eqref{eq:compression}, the matrix coefficients in \eqref{eq:reach} are unchanged on the cut \(K_n\). Hence \(f_n(v_n,w_n)\ge\mu_n\) on this event.

Taking expectations in \eqref{eq:rec} and using Cauchy--Schwarz to bound \(\E(\norm{v_j}\norm{w_j})\) by one, we obtain
\[
 f_M(\Pi_Mu,\Pi_My)
   \ge\E f_n(v_n,w_n)-\sum_{j=n+1}^M\theta_j
   \ge\mu_n/2-\sum_{j>n}\theta_j\ge\mu_n/4 .
\]
For a maximizing \(q_M\in\F_M\), it follows from \eqref{eq:transfer} that
\[
 \re\ip{q_M(T_0)u}{y}\ge
   \mu_n/4-\sum_{j>M}\theta_j-2\norm{u-\Pi_M u}-2\norm{y-\Pi_M y}.
\]
The index \(n\), and therefore \(\mu_n>0\), was fixed before letting \(M\to\infty\). The right side is consequently positive for all sufficiently large \(M\). Thus no unit vector \(y\) is orthogonal to the cyclic subspace generated by \(u\), which proves transitivity.

\subsection{The prescribed rank-one operator}\label{sec:similarity}
The construction so far gives a transitive quasinilpotent operator \(T_0\) on \(\HH\) and a pair \(e,\psi\) satisfying \eqref{eq:limitG}--\eqref{eq:jets}. We need an isomorphism \(L:\HH\to H\) satisfying \(Le=x\) and \(\varphi L=\psi\). The compatibility condition is \(\psi(e)=\varphi(x)=c_0\).

If \(c_0\ne0\), choose a Hilbert space isomorphism from \(\ker\psi\) onto \(\ker\varphi\) and extend it by \(Le=x\) on the complementary lines. If \(c_0=0\), choose an isomorphism of the same kernels sending \(e\) to \(x\), by identifying the orthogonal complements of these lines inside the kernels. Extend it by \(Lu=v\), where \(\psi(u)=\varphi(v)=1\). Both constructions use closed direct sums and give bounded isomorphisms with the stated properties.

Set \(T=LT_0L^{-1}\). Then \(T\) is transitive and quasinilpotent, and
\[
   T+\alpha F=L(T_0+\alpha e\otimes\psi)L^{-1},\qquad
   \varphi(T^jx)=\psi(T_0^je)\qquad(j\ge0).
\]
In particular \(G_{T,x,\varphi}=G\), and all the prescribed moments are attained. It remains to read the spectral information from this single entire function.

\section{The spectra of the perturbations}\label{sec:spectra}

For the operator just constructed, Section~\ref{sec:determinant} identifies the nonzero spectral points and their algebraic multiplicities. At \(\alpha=1\), \eqref{eq:limitG} gives \(\sigd(T+F)=\Lambda\). The essential spectral point zero completes the description of \(\sigma(T+F)\). It remains to establish the divergence in \eqref{eq:divergence} at every other nonzero parameter.

\subsection{Growth on a sequence of intervals}
We next show that the zeros assigned to \(G\) account for a negligible part of its growth on certain intervals. For \(k\ge1\), the Fourier coefficient of \(\re g(te^{i\theta})\) at frequency \(k\) is \(t^k[z^k]g/2\). Since \(\re g\) has mean zero, we obtain
\begin{equation}\label{eq:fourier}
 \big|[z^k]g\big|t^k
 \le 2\av_{|z|=t}|\re g(z)|
 =4\Nev(t,e^g)
 \le 4\big[\Nev(t,G)+\Nev(t,\Omega)\big].
\end{equation}
For the last inequality, write \(e^g=G/\Omega\) off the zero set. Jensen's formula and \(\Omega(0)=1\) give \(\av_{|z|=t}\log|\Omega(z)|\ge0\), so the mean of \(\log^+(1/|\Omega|)\) is at most \(\Nev(t,\Omega)\).

For \(t\in[R_j,2R_j]\), take \(k=\nu_j\) in \eqref{eq:fourier}. Using \eqref{eq:intervalchoice}, \eqref{eq:retained} and monotonicity of \(\Nev(t,\Omega)\), we get
\begin{equation}\label{eq:intervalgrowth}
 \Nev(t,G)\ge 2j L_j(R_j)-\Nev(t,\Omega)\ge (2j-1)L_j(R_j).
\end{equation}
In particular, for every fixed \(p>0\),
\begin{equation}\label{eq:dominates}
 \sup_{R_j\le t\le2R_j}
        \frac{1+\Nev(t,\Omega)+t^p}{\Nev(t,G)}
              \longrightarrow0 .
\end{equation}
These intervals are independent of the perturbation parameter \(\alpha\).

\subsection{Counting simple eigenvalues}
For \(a\ne G(0)\), let \(N(t,a;G)\) denote the sum of \(\log(t/|z|)\) over all solutions of \(G(z)=a\) in \(|z|<t\), counted with multiplicity. Write \(\nbar(t,a;G)\) for the sum counting each distinct solution once, and \(\Nsimple(t,a;G)\) for the sum restricted to simple solutions. These integrated counts are continuous in the radius since a zero crossing the boundary contributes the weight \(\log(t/|z|)\), which is zero at the crossing. Thus the estimates extend to radii whose circles contain zeros.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:gauges}]
Fix \(\alpha\in\C\setminus\{0,1\}\) and put \(b=1-\alpha^{-1}\). Then \(b\ne0,1\). Apply Nevanlinna's second main theorem with the three values \(0,b,\infty\), in the truncated form stated in \cite[Eq.~(2.2)]{KZ}. Since \(G\) is entire, the pole count vanishes. Outside a set of radii of finite linear measure we have
\begin{equation}\label{eq:secondmain}
 \Nev(t,G)\le \nbar(t,0;G)+\nbar(t,b;G)
       +O_b\big(\log^+\Nev(t,G)+\log t\big).
\end{equation}
The exceptional set may depend on \(b\). The interval \([R_j,2R_j]\) has length \(R_j\to\infty\), whereas the exceptional set has finite total length. Hence, for every sufficiently large \(j\), we can choose \(\rho_j\in[R_j,2R_j]\) outside that set. By \eqref{eq:limitG} and Jensen's formula,
\[
 \nbar(t,0;G)\le N(t,0;\Omega)\le\Nev(t,\Omega).
\]
Thus \eqref{eq:dominates} makes both this term and the error in \eqref{eq:secondmain} negligible compared with \(\Nev(\rho_j,G)\). It follows that
\[
 \nbar(\rho_j,b;G)\ge(1-o(1))\Nev(\rho_j,G).
\]
On the other hand, \(G(0)-b=1/\alpha\ne0\), so Jensen's formula applied to \(G-b\) gives
\[
 N(t,b;G)=\av_{|z|=t}\log|G(z)-b|-\log|1-b|
          \le\Nev(t,G)+O_b(1).
\]
A root of multiplicity \(m\) contributes \(2-m\) times its logarithmic weight to \(2\nbar-N\). This is exactly its contribution to the simple count when \(m=1\) and is nonpositive otherwise. Hence
\[
 \Nsimple(\rho_j,b;G)\ge 2\nbar(\rho_j,b;G)-N(\rho_j,b;G)
                 \ge (1-o(1))\Nev(\rho_j,G).
\]
To pass from the integrated count to the number of eigenvalues, set
\[
 E_j(\alpha)=\{\mu\in\sigs(T+\alpha F):|\mu|>1/(2R_j)\}.
\]
By Section~\ref{sec:multiplicity}, the simple solutions of \(G(z)=b\) correspond to the algebraically simple nonzero eigenvalues \(\mu=1/z\). As \(\rho_j\le2R_j\), all terms outside \(E_j(\alpha)\) vanish. Hence
\begin{equation}\label{eq:ordinarycount}
 \Nsimple(\rho_j,b;G)
   =\sum_{\mu\in E_j(\alpha)}\log^+(\rho_j|\mu|)
   \le \# E_j(\alpha)\,\log(1+2R_j\norm{T+\alpha F}).
\end{equation}
Fix \(k\ge1\). Combining the lower bound for \(\Nsimple\) with \eqref{eq:ordinarycount} gives a lower bound for \(\# E_j(\alpha)\). By monotonicity of \(h_k\), \eqref{eq:gaugetarget} and \eqref{eq:intervalgrowth}, for \(j\ge k\) we obtain
\begin{align*}
 \sum_{\mu\in E_j(\alpha)}h_k(|\mu|)
 &\ge h_k(1/(2R_j))\,\# E_j(\alpha)\\
 &\ge (1-o(1))(2j-1)
       \frac{\log^2(2+R_j)}{\log(1+2R_j\norm{T+\alpha F})}
   \longrightarrow\infty .
\end{align*}
This proves \eqref{eq:divergence}. The integer powers included in the sequence give divergence for every real \(p>0\) by comparison on \(0<|\mu|\le1\). The operator and the thresholds \(1/(2R_j)\) were fixed before \(\alpha\). The intermediate radii \(\rho_j\) and the constants in the estimates may depend on \(\alpha\).
\end{proof}

\subsection{Restrictions on compact realizations}\label{sec:rates}
\begin{proof}[Proof of Corollary~\ref{cor:rates}]
First take any \(T\) satisfying the conclusions of Theorem~\ref{thm:main}. Suppose that \(K\) is compact and that \(B=K+\alpha F\) has the same spectrum as \(T+\alpha F\) for some \(\alpha\ne0,1\). List the algebraically simple nonzero eigenvalues \(\mu_j\) of \(T+\alpha F\) in nonincreasing order of modulus. They form an infinite sequence tending to zero. They are distinct eigenvalues of \(B\), whatever their multiplicities for \(B\) may be. We claim that
\begin{equation}\label{eq:singularbound}
                   |\mu_{2n}|^2\le \norm B\,s_n(K)\qquad(n\ge1).
\end{equation}

Indeed, let \(E\) be the span of eigenvectors of \(B\) for \(\mu_1,\ldots,\mu_{2n}\). This is a \(2n\)-dimensional invariant subspace. Truncating the singular value decomposition of \(K\) gives an operator \(D\) of rank at most \(n-1\) with \(\norm{K-D}=s_n(K)\). Since \(D+\alpha F\) has rank at most \(n\), we can choose an orthonormal basis of \(E\) whose first \(n\) vectors belong to \(\ker(D+\alpha F)\). On these vectors \(B\) agrees with \(K-D\). Hadamard's determinant inequality in this basis gives
\[
 |\mu_{2n}|^{2n}\le\prod_{j=1}^{2n}|\mu_j|
      =|\det(B|_E)|\le s_n(K)^n\norm B^n,
\]
which proves \eqref{eq:singularbound}. In particular, \(\sum_n s_n(K)^p<\infty\) for some \(p>0\) would imply \(\sum_j|\mu_j|^{2p}<\infty\), since \(|\mu_{2n+1}|\le|\mu_{2n}|\). This excludes all the Schatten classes claimed above.

We now choose \(T\). To exclude the prescribed rate, define the gauge
\[
       \eta(t)=2^{-\#\{j\ge1:\sqrt{r_j}\ge t\}}\qquad(t>0).
\]
The count is finite for each \(t>0\) and tends to infinity as \(t\downarrow0\). In particular, \(\eta(\sqrt{r_n})\le2^{-n}\). Before applying Corollary~\ref{cor:gauges}, adjoin to the given family the gauges
\[
   t\longmapsto h(t^3)\qquad
         \bigl(h\in\{h_1,h_2,\ldots\}\cup\{\eta\}\bigr).
\]
For the resulting \(T\) and any \(K,\alpha\) as above, \eqref{eq:singularbound} gives
\[
     |\mu_{2n}|^3\le |\mu_{2n}|\norm B\,s_n(K)\le s_n(K)
\]
for all sufficiently large \(n\). The extra factor \(|\mu_{2n}|\) absorbs the unknown norm of \(B\) without any regularity assumption on the gauges. For each such \(h\), the series \(\sum_j h(|\mu_j|^3)\) diverges by construction. Its even subseries also diverges by monotonicity, so \(\sum_n h(s_n(K))=\infty\). This gives the first assertion in \eqref{eq:rates}. If \(s_n(K)=O(r_n)\), then eventually \(s_n(K)\le\sqrt{r_n}\), whence \(\eta(s_n(K))\le2^{-n}\). This contradicts the conclusion for \(\eta\) and proves the second assertion.
\end{proof}

\subsection{Distances to the spectrum and to the numerical range}
For a bounded self-adjoint operator \(S\) and a rank-one perturbation \(R\), Hansmann \cite[Corollary~1]{Hans13} proved that
\[
 \sum_{\mu\in\sigd(S+R)}\operatorname{dist}(\mu,\sigma(S))^p
       \le C_p\norm R^p \qquad (p>1).
\]
This belongs to the theory of spectral variation developed for self-adjoint pairs by Kato \cite{Kato}. For general bounded \(S\), the estimate holds with the numerical range \(W(S)\) in place of \(\sigma(S)\), with constant one for \(p\ge1\) \cite[Theorem~2.1]{Hans11}. Here \(W(S)=\{\ip{Su}{u}:\norm u=1\}\), and all Schatten norms of \(R\) equal \(\norm R\).

For our \(T\), the distance to \(\sigma(T)\) is simply \(|\mu|\). Take \(\Lambda=\varnothing\). At \(\alpha=1\) the sum over nonzero eigenvalues is zero. For every \(\alpha\ne0,1\) it diverges even if we retain only the simple eigenvalues and replace the power by any one of the prescribed gauges. This happens for arbitrarily small \(\norm{\alpha F}\). Hansmann \cite[Corollary~3.5]{Hansmann} already prescribes distances of simple eigenvalues for an individual perturbation. Here the divergence holds simultaneously along the entire set \(\C\setminus\{0,1\}\) for the same transitive \(T\).

\section{Decay along a subsequence}\label{sec:decay}

We now prove Theorem~\ref{thm:all}. We work on a complex Banach space \(X\) and use the same definition of transitivity as on \(H\). Write
\[
                \tau_-(T)=\liminf_{n\to\infty}n\norm{T^n}^{1/n}.
\]
If this number is finite, then \(r(T)=0\) by the spectral radius formula. For a quasinilpotent \(T\), Atzmon's Proposition~3 \cite{Atzmon}, applied to \(I+T\) with \(\alpha=1/2\), gives the equivalence
\[
 \sup_{n\ge1} n\norm{T^n}^{1/n}<\infty
 \quad\Longleftrightarrow\quad
 \norm{(\lambda I-T)^{-1}}\le K\exp(b/|\lambda|)
 \quad(\lambda\ne0)
\]
for some \(K,b>0\). Bra\v{c}i\v{c} et al.\ \cite[Theorem~6.3]{BDKMP} use an upper limit to constrain the exceptional scalar of a rank-one perturbation. For a perturbation with finite spectrum we can determine the form of the scalar function \(G_{T,x,\varphi}\) from the lower limit alone. We need estimates for the resolvent only on a sequence of expanding discs.

\begin{proposition}[Finite spectra under subsequential power decay]\label{prop:decay}
Let \(T\in\B(X)\) satisfy \(\tau_-(T)<\infty\), and let \(F=x\otimes\varphi\) have rank one. If \(T+F\) has only finitely many distinct nonzero spectral values, then
\[
            G_{T,x,\varphi}(z)=P(z)e^{az},\qquad
               P(0)=1,\qquad \mathrm e |a|\le\tau_-(T)
\]
for a polynomial \(P\) and \(a\in\C\). In particular, if \(T+F\) is quasinilpotent, then \(G_{T,x,\varphi}(z)=\exp(-\varphi(x)z)\).
\end{proposition}
\begin{proof}
By \eqref{eq:eigen}, \(G=G_{T,x,\varphi}\) has only finitely many zeros. Let \(P\) be the product of \(1-z/\zeta\) over these zeros, counting multiplicities. Then \(G=P\exp g\) for an entire function \(g\) with \(g(0)=0\).

Choose \(C>\max\{1,\tau_-(T)\}\) and a subsequence along which \(n\norm{T^n}^{1/n}\le C\). For \(R_n=n/(2C)\) and \(|z|\le R_n\), we have \(\norm{(zT)^n}\le2^{-n}\), and hence
\[
 \begin{aligned}
 (I-zT)^{-1}&=\left(\sum_{j=0}^{n-1}(zT)^j\right)(I-(zT)^n)^{-1},\\
 \norm{(I-zT)^{-1}}&\le2n(1+R_n\norm T)^{n-1}.
 \end{aligned}
\]
On the circle of radius \(R_n\), \(|P|\) is bounded below by a positive constant for all large \(n\). Therefore \(\max_{|z|\le R_n}\re g(z)=O(n\log n)\) by the maximum principle. The Borel--Carath\'eodory inequality on the disc of radius \(R_n/2\) and Cauchy's inequalities give
\[
             |g^{(k)}(0)|=O_k(n^{1-k}\log n)\longrightarrow0\quad(k\ge2).
\]
Thus \(g(z)=az\). For \(a\ne0\), write \(P(z)=\sum_{j=0}^s p_j z^j\), with \(p_s\ne0\). Comparison of coefficients for \(n\ge s\) yields
\[
 -\varphi(T^nx)=\frac{a^{n+1}}{(n+1)!}
          \sum_{j=0}^s p_j a^{-j}\frac{(n+1)!}{(n+1-j)!}.
\]
The sum is a polynomial of degree \(s\) in \(n\), with nonzero leading coefficient \(p_sa^{-s}\). It is therefore nonzero for all sufficiently large \(n\), and its \(n\)-th root in modulus tends to one. Stirling's formula yields \(n|\varphi(T^nx)|^{1/n}\to \mathrm e|a|\). The bound \(|\varphi(T^nx)|\le\norm\varphi\norm x\norm{T^n}\) proves the inequality for \(a\ne0\), and for \(a=0\) it is immediate. When \(T+F\) is quasinilpotent, \(P=1\), and the linear coefficient gives \(a=-\varphi(x)\).
\end{proof}

\begin{corollary}[Consequences of subsequential power decay]\label{cor:fast}
Let \(X\) be infinite-dimensional. If \(T\in\B(X)\) is transitive and \(\tau_-(T)=0\), every rank-one perturbation of \(T\) has infinitely many distinct nonzero eigenvalues. If \(T\) is transitive and \(\tau_-(T)<\infty\), no rank-one operator of square zero can preserve quasinilpotence.
\end{corollary}
\begin{proof}
In the first case, finitely many nonzero spectral values would imply that \(G_{T,x,\varphi}\) is a polynomial. Hence \(\varphi(T^jx)=0\) for all \(j\ge l\) for some \(l\). A transitive operator on an infinite-dimensional space cannot be zero, and its kernel is a proper closed invariant subspace. Thus it is injective and \(T^lx\ne0\). Its orbit lies in \(\ker\varphi\), a contradiction. All the nonzero spectral values are eigenvalues by \eqref{eq:eigen}. In the second case, if \(F^2=0\) then \(\varphi(x)=0\), and quasinilpotence of \(T+F\) would force \(G_{T,x,\varphi}=1\), again contradicting transitivity.
\end{proof}

\subsection{A criterion for weighted shifts}
For a quasinilpotent operator \(S\), denote by \(K(S,F)\) the set of all \(\alpha\in\C\) for which \(S+\alpha F\) is quasinilpotent. The criterion below covers the case \(\liminf_n n s_n^{1/n}=0<\limsup_n n s_n^{1/n}\) singled out after \cite[Theorem~6.3]{BDKMP}.

\begin{corollary}[Exceptional parameters for monotone weighted shifts]\label{cor:shift}
Let \(S_\omega e_j=\omega_j e_{j+1}\) be a quasinilpotent weighted shift on \(\ell^p\), \(1\le p<\infty\), with positive nonincreasing weights indexed by \(j\ge1\). Set \(s_0=1\) and \(s_n=\prod_{j=1}^n\omega_j\). For every \(\alpha_0\ne0\) the following are equivalent.
\begin{enumerate}
 \item There is a rank-one operator \(F\) such that \(K(S_\omega,F)=\{0,\alpha_0\}\).
 \item \(\displaystyle\liminf_{n\to\infty}n s_n^{1/n}>0\).
\end{enumerate}
\end{corollary}
\begin{proof}
Monotonicity gives \(\norm{S_\omega^n}=s_n\). If the lower limit vanishes and \(S_\omega+\alpha_0F\) is quasinilpotent, write \(F=x\otimes\varphi\). Proposition~\ref{prop:decay} applied to \(\alpha_0F\) gives \(G_{S_\omega,\alpha_0 x,\varphi}\equiv1\). Thus all the moments vanish and \eqref{eq:eigen} gives \(K(S_\omega,F)=\C\).

Conversely, use the construction of \cite[Example~6.2]{BDKMP}. Choose \(\gamma\) with \(0<\mathrm e|\gamma|<\liminf_n n s_n^{1/n}\) and put
\[
 F=e_1\otimes\varphi,\qquad
 \varphi(e_{n+1})=-\frac{\gamma^{n+1}}{\alpha_0(n+1)!\,s_n}
                         \quad(n\ge0).
\]
By Stirling's formula the upper limit of \(|\varphi(e_{n+1})|^{1/n}\) is strictly less than one. The coordinates therefore define a bounded functional for every \(p\) in the stated range. Since \(S_\omega^ne_1=s_ne_{n+1}\), we have
\[
 G_{S_\omega,\alpha e_1,\varphi}(z)
       =1+\frac{\alpha}{\alpha_0}(e^{\gamma z}-1).
\]
This function is zero-free for \(\alpha=0\) and \(\alpha=\alpha_0\). For every other \(\alpha\) the equation \(e^{\gamma z}=1-\alpha_0/\alpha\) has a solution, which proves the claim.
\end{proof}

\subsection{Two rates of decay}
The discussion following \cite[Corollary~6.7]{BDKMP} proposes a route to Question~1 via the operator \(Q\) of Gallardo-Guti\'errez and Read \cite{GR} on \(\ell^1\). Every positive power of \(Q\) is transitive. It would thus suffice to show that \(n\norm{(Q^k)^n}^{1/n}\to0\) for some \(k\). Our argument uses a Hilbert space operator for which we can prescribe the decay along a subsequence.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Apply Badea's theorem \cite[Theorem~A]{BadeaPower} over \(\C\) with the zero matrix on a one-dimensional space, \(\delta=1\) and \(a_k=k^{-2k}\) for \(k\ge1\). Part~(d) gives a transitive quasinilpotent \(A\) and integers \(d_j\to\infty\) with \(\norm{A^{d_j}}\le d_j^{-2d_j}\). Thus \(d_j\norm{A^{d_j}}^{1/d_j}\le d_j^{-1}\), and Corollary~\ref{cor:fast} applies.

For the half-space assertion, use the argument in \cite[\S6]{Noel}. Fix a rank-one \(R\) and choose distinct nonzero eigenvalues \(\mu_j\), \(j\ge1\), of \(A+R\). They are isolated by \eqref{eq:eigen}. Let \(M\) be the closed span of the eigenspaces for the even indices. It is hyperinvariant because each eigenspace is. The Riesz projections for the odd indices annihilate \(M\) and separate the corresponding eigenvectors modulo \(M\). Hence both \(M\) and \(H/M\) are infinite-dimensional.

For sharpness we give the construction of \cite[Proposition~7.5]{BDKMP} in this setting. Fix \(x\ne0\) and a nonzero functional \(\varphi\) annihilating \(x,Ax,A^2x\). Put \(N=x\otimes\varphi\) and \(D=NA-AN\). Neither \(A\) nor \(A^*\) has an eigenvector, so \(x,Ax\) are linearly independent, as are \(\varphi,\varphi A\). Thus \(D\) has rank two. Since \(N^2=NAN=NA^2N=0\), we have \(D^2=0\) and
\[
         (I+\alpha N)A(I-\alpha N)=A+\alpha D
                      \qquad(\alpha\in\C).
\]
This proves the last assertion.
\end{proof}

The AI-generated draft deposited by Noel \cite{Noel} proposes a negative answer to Question~1 on \(\ell^1\) by a quantitative modification of Sirotkin's construction \cite{Sirotkin}. The entire-function argument in \cite[\S5]{Noel} also applies to the particular \(A\) above. Indeed, on the circle of radius \(r_j=d_j^2/2\), we have \(\norm{(zA)^{d_j}}\le2^{-d_j}\). The finite sum in the proof of Proposition~\ref{prop:decay} gives
\[
 \log\max_{|z|=r_j}\norm{(I-zA)^{-1}}=O(d_j\log d_j)=o(r_j).
\]
By \eqref{eq:G}, the same bound holds for the logarithm of the maximum modulus of \(G_{A,x,\varphi}\) for each fixed \(x\ne0\) and \(\varphi\ne0\). Hence finitely many zeros would force a polynomial, which transitivity excludes as in Corollary~\ref{cor:fast}. Proposition~\ref{prop:decay} also treats positive finite lower limits and yields the bound on the exponential factor.

For Question~2 the same observation yields a positive answer under a growth hypothesis, as noted in \cite[\S6]{Noel}. Suppose \(T\) and \(T+F\) are quasinilpotent and
\[
 \liminf_{r\to\infty}\frac{1}{r}\log\max_{|z|=r}\norm{(I-zT)^{-1}}=0 .
\]
Then \(G_{T,x,\varphi}=\exp g\) with \(g(0)=0\). By \eqref{eq:G}, \(\max_{|z|=r}\re g(z)=o(r)\) along a sequence of radii. Borel--Carath\'eodory and Cauchy's inequalities force every positive-order derivative of \(g\) at zero to vanish. Thus \(G_{T,x,\varphi}=1\), and the cyclic subspace of \(x\) lies in \(\ker\varphi\). In particular, the operator constructed in Theorem~\ref{thm:main} for \(\Lambda=\varnothing\) necessarily violates this growth hypothesis.

Now suppose that the function \(\Omega\) chosen in the proof of Theorem~\ref{thm:main} has finite order. This includes every finite list and, in particular, the empty list. The operator \(T\) constructed there satisfies, for every \(\theta>0\),
\begin{equation}\label{eq:slow}
                  n^\theta\norm{T^n}^{1/n}\longrightarrow\infty .
\end{equation}
Indeed, \(\Nev(t,\Omega)=O(t^q)\) as \(t\to\infty\) for some \(q>0\). If \(n^\theta\norm{T^n}^{1/n}\le C\) along a subsequence for some \(C>0\), take \(s_n=n^\theta/(2C)\) along it. The resolvent bound in the proof of Proposition~\ref{prop:decay}, now on \(|z|\le s_n\), gives \(\Nev(s_n,G)=O(n\log n)\) by \eqref{eq:G}. Consequently \eqref{eq:fourier} yields
\[
 \big|[z^k]g\big|=O_k\!\left(\frac{n\log n+s_n^q}{s_n^k}\right)
                   \longrightarrow0\qquad(k>\max\{q,1/\theta\}).
\]
This contradicts \eqref{eq:retained}. The finite-order assumption is used only for \eqref{eq:slow}.

The lower and upper limits in the decay criterion can differ even for a direct sum of nilpotent matrices. Let \(m_0=2\), \(m_{j+1}=m_j^4\) and \(D=\bigoplus_{j\ge0}m_j^{-2}J_{m_{j+1}}\), where \(J_s\) is the nilpotent forward shift of size \(s\). For \(m_j\le n<m_{j+1}\), the preceding blocks vanish after taking the \(n\)-th power and the \(j\)-th block attains its norm. Thus \(\norm{D^n}^{1/n}=m_j^{-2}\) on this interval. Taking \(n=m_j\) and \(n=m_{j+1}-1\) gives lower limit zero and upper limit infinity for \(n\norm{D^n}^{1/n}\).

\section*{Acknowledgments and declarations}
\noindent\textbf{Funding.} Daniel Kmita was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par
\smallskip
\noindent\textbf{Competing interests.} The authors declare that they have no competing interests.\par
\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed in this study.\par

\end{document}